\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{body}{encoding=T1,family=lmr,series=m,shape=n}
\UseMicrotypeSet[expansion]{body}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!45!black,urlcolor=blue!55!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\FDF}{\mathrm{FDF}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\Cfour}{\vec{C}_4}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\pos}[1]{(#1)_+}

\title[Exact Fon-Der-Flaass bounds at every order]{Exact Fon-Der-Flaass Bounds at Every Order:\\Attainment, Stability, and Extremal Structure}
\author{Haozun Huang}
\address{Independent Researcher}
\email{huanghaozun@alumni.hust.edu.cn}

\urladdr{\url{https://orcid.org/0009-0001-3656-0400}}
\date{December 23, 2026}
\hypersetup{pdfauthor={Haozun Huang},pdftitle={Exact Fon-Der-Flaass Bounds at Every Order: Attainment, Stability, and Extremal Structure}}

\begin{document}

\begin{abstract}
We determine the exact minimum number of edges in a Fon-Der-Flaass $(3,4)$-graph at every order $N\ge0$. For $N=3n$, $3n+1$, and $3n+2$, respectively, the minimum is
\[
  n(n-1)(2n-1),\qquad n^2(2n-1),\qquad n^2(2n+1).
\]
Balanced cyclic tripartite orientations attain all three values. We express twice the difference between the complementary edge count and its proposed maximum as a shadow functional minus an out-degree penalty. We bound these terms by repairing a bipartite core, discharging its exterior and using Ferrers nesting and directed symmetrization. A rational weight transfer handles shadows without a positive core. We prove nonuniqueness for orientations ($N\ge4$) and triple systems ($N\ge9$), local quadratic stability, and a classification for complete multipartite shadows. For $N\ge7$ each such extremizer has a balanced tripartite representation preserving every labelled triple. We formalize the main bounds and structural results in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A \emph{$(3,4)$-graph} is a $3$-uniform hypergraph in which every four vertices span an edge. Tur\'an \cite{Turan1941,Turan1961} conjectured that the minimum number $f(N)$ of edges on $N$ vertices is the function $\varphi(N)$ in Theorem~\ref{thm:exact}, of asymptotic density $4/9$ \cite{Keevash2011}. At $N=3n$, Kostochka \cite{Kostochka1982} and Brown \cite{Brown1983} constructed exponentially many nonisomorphic examples with this count. We prove the exact formula for the class introduced by Fon-Der-Flaass \cite{FonDerFlaass1988}. The unrestricted problem remains open.

An \emph{oriented graph} $\Gamma$ on $V$ has no loops and at most one arc per unordered pair. We call it \emph{$\Cfour$-free} if it has no induced directed four-cycle, that is, a cycle $a\to b\to c\to d\to a$ on distinct vertices with both diagonals absent. Define
\begin{equation}\label{eq:fdf-def}
  \FDF(\Gamma)=\left\{e\in\binom V3 \ \middle|\
  \begin{array}{l}\Gamma[e]\text{ has no isolated vertex}\\
  \text{and no vertex of out-degree two}\end{array}\right\},
  \qquad \cH(\Gamma)=\binom V3\setminus\FDF(\Gamma).
\end{equation}
If all four triples on a $4$-set belonged to $\FDF$, every vertex there would have total degree at least two and out-degree at most one. Summing forces equality throughout, giving an induced $\Cfour$. Thus $\cH(\Gamma)$ is a $(3,4)$-graph whenever $\Gamma$ is $\Cfour$-free. It agrees with the construction of \cite{FonDerFlaass1988} on the reversed orientation, since condition~(T1) there uses in-degree two.

Fon-Der-Flaass \cite[pp.~546--550]{FonDerFlaass1988} exhibited the Tur\'an, Brown and Kostochka examples in this class, characterized equality on balanced complete tripartite shadows at $N=3n$ and proved an asymptotic lower bound of $3/7$. He asked whether the construction could disprove $f(N)=\varphi(N)$. Razborov \cite[Footnote~1 and Conjecture~2]{Razborov2011} formulated the asymptotic $4/9$ conjecture, proved $7/16$ in general and obtained $4/9$ for complete multipartite and dense shadows. Phan \cite{Phan2025} gave an elementary proof of $7/16$. Bettens \cite{Bettens2026} proved the full asymptotic conjecture. Section~\ref{sec:formal} explains the finite bound obtained from his theorem by independent blow-ups.

\begin{theorem}[Exact bound at every order]\label{thm:exact}
Let $N\ge0$, set $n=\lfloor N/3\rfloor$, and let $\Gamma$ be a $\Cfour$-free oriented graph on $N$ vertices. Then
\begin{equation}\label{eq:exact}
  2|\FDF(\Gamma)|\le B_N,\qquad
  |\cH(\Gamma)|\ge \varphi(N)\coloneqq \binom N3-\tfrac12 B_N,
\end{equation}
where $B_N$ and $\varphi(N)$ are given by
\[
  \begin{array}{c@{\qquad}c@{\qquad}c}
  \toprule N & B_N & \varphi(N)\\ \midrule
  3n   & n^2(5n-3)          & n(n-1)(2n-1)\\
  3n+1 & n(5n^2+2n-1)       & n^2(2n-1)\\
  3n+2 & n(n+1)(5n+2)       & n^2(2n+1)\\ \bottomrule
  \end{array}
\]
Both bounds are attained at every order $N\ge0$.
\end{theorem}

\begin{proof}[Attainment]
Partition $V$ into independent sets $X,Y,Z$ of sizes $a=\lfloor(N+2)/3\rfloor$, $b=\lfloor(N+1)/3\rfloor$, $c=\lfloor N/3\rfloor$. Orient $X\to Y\to Z\to X$. Every directed cycle has length divisible by three. A triple in $\FDF$ meets all three parts or has two vertices in one part and one in its successor. Thus
\[
  |\FDF| = abc + \binom a2 b + \binom b2 c + \binom c2 a.
\]
Substitution gives $B_N/2$ in each case, so $B_N$ is even. The upper bound will therefore also prove optimality among cyclic blow-ups with arbitrary part sizes.
\end{proof}

\begin{corollary}[Quantitative density]\label{cor:any-N}
For every $N\ge3$ and every $\Cfour$-free oriented graph $\Gamma$ on $N$ vertices,
\[
  \frac{|\cH(\Gamma)|}{\binom N3}
  \ge \frac49 - \frac{6N-10}{9(N-1)(N-2)}
  \ge \frac49 - \frac{2}{3(N-2)}.
\]
The first inequality is attained whenever $3\mid N$, so the leading $1/N$ coefficient $2/3$ is asymptotically sharp. In particular, density at least $4/9-\varepsilon$ holds for every real $\varepsilon>0$ whenever $N\ge 2+\lceil 2/(3\varepsilon)\rceil$.
\end{corollary}

\begin{proof}
Substitution gives $27B_N\le N^2(5N-9)$, with equality for $3\mid N$. Apply \eqref{eq:exact} and divide by $\binom N3$ for the first bound. For the second use $6N-10<6(N-1)$.
\end{proof}

\subsection*{Overview of the proof}
Section~\ref{sec:reduction} reduces the problem to comparing a shadow functional $H$ with an out-degree penalty $D_h$. Sections~\ref{sec:core}--\ref{sec:nocore} bound $H$ by repairing a bipartite core or transferring vertex weights. Sections~\ref{sec:ferrers}--\ref{sec:clone} bound $D_h$ by Ferrers nesting and symmetrization. Section~\ref{sec:closure} combines the bounds, analytically for $r\ge15$ and by finite checks for $2\le r\le14$. Section~\ref{sec:extremizers} treats equality and stability.

\section{An Identity for the Triple Count}\label{sec:reduction}

Let $G$ be the simple graph underlying $\Gamma$, called its \emph{shadow}. Write $u\to v$ for an arc and $u\sim v$ for a shadow edge. Write $o_S(u),d_S(u)$ for the out-degree and shadow degree into $S$, abbreviated to $o_u,d_u$ for $S=V$. For a graph $R$ on $S$, let $e(R),T(R),O_R(S)$ count its edges, triangles and triples spanning an odd number of edges. Put $M=e(G)=\sum_u o_u$, $T=T(G)$ and $O(S)=O_{G[S]}(S)$. Set
\begin{equation}\label{eq:global-params}
  h\coloneqq \lceil N/3\rceil,\qquad
  s\coloneqq 3h-N\in\{0,1,2\},\qquad
  t\coloneqq N-2h=h-s,
\end{equation}
so $N=3t+2s=2h+t$. Define the \emph{out-degree dispersion} and the \emph{shadow functionals} by
\begin{align}
  D_h(\Gamma) &\coloneqq \sum_{v\in V}(h-o_v)(h-o_v-1), \label{eq:def-D}\\
  H_0(\Gamma) &\coloneqq tM - O(V) - t^2(N-t), \qquad
  H(\Gamma) \coloneqq H_0(\Gamma) + s(s-1). \label{eq:def-H}
\end{align}
We abbreviate $D=D_h(\Gamma)$.

\begin{lemma}[Odd-triple identity]\label{lem:odd-id}
For every simple graph $R$ on a finite vertex set $S$,
\begin{equation}\label{eq:odd-id}
  O_R(S) = |S|\,e(R) - \sum_{v\in S} d_R(v)^2 + 4T(R).
\end{equation}
\end{lemma}

\begin{proof}
For a triple spanning $j$ edges the parity indicator is $j-2\binom j2+4\binom j3$. Summing gives $(|S|-2)e(R)-2\sum_v\binom{d_R(v)}2+4T(R)$, which simplifies to \eqref{eq:odd-id}.
\end{proof}

\begin{proposition}[Global reduction]\label{prop:global-red}
For every integer $N\ge0$ and every oriented graph $\Gamma$ on $N$ vertices,
\begin{align}
  2|\FDF(\Gamma)| + D_h(\Gamma) &= tM - O(V) + Nh(h-1), \label{eq:fdf-D-odd}\\
  2|\FDF(\Gamma)| - B_N &= H(\Gamma) - D_h(\Gamma). \label{eq:fdf-H-D}
\end{align}
Moreover, $D_h(\Gamma)$ is a nonnegative even integer and $H(\Gamma)-D_h(\Gamma)$ is even, so $2|\FDF(\Gamma)|\le B_N$ is equivalent to $H(\Gamma)<D_h(\Gamma)+2$.
\end{proposition}

\begin{proof}
A triple with $m$ edges has no isolated vertex precisely when $m\ge2$, and $2\ind{m\ge2}=m-\ind{m\text{ odd}}$. Among these triples, each excluded by \eqref{eq:fdf-def} has a unique vertex of out-degree two. Counting and expanding \eqref{eq:def-D} gives
\begin{align*}
  2|\FDF(\Gamma)|&=(N-2)M-O(V)-2\sum_v\binom{o_v}{2},\\
  D&=Nh(h-1)-2(h-1)M+2\sum_v\binom{o_v}{2}.
\end{align*}
Adding gives \eqref{eq:fdf-D-odd}. In each residue class $B_N=Nh(h-1)+t^2(N-t)-s(s-1)$, giving \eqref{eq:fdf-H-D}. Now $B_N$ is even and each summand of $D$ is a product of consecutive integers.
\end{proof}

For $N\le2$ there are no triples. For $N=4$, Section~\ref{sec:intro} gives $|\FDF|\le3=B_4/2$. All remaining orders have $t\ge1$.

\section{Bipartite Cores and Repair}\label{sec:core}

Sections~\ref{sec:core} and~\ref{sec:outer} concern only the shadow $G$. We allow any integers $t\ge1$, $s\ge0$ with $N=3t+2s$, since Section~\ref{sec:nocore} scales both parameters by a common denominator.

\subsection{Core selection and local error-degree caps}
Call a pair $(A,B)$ of disjoint subsets of $V$ \emph{admissible} if $|A|,|B|\ge t$. Write $U\coloneqq A\cup B$, $C\coloneqq V\setminus U$, and set
\[
  \alpha\coloneqq |A|-t\ge0,\qquad \beta\coloneqq |B|-t\ge0,\qquad
  R\coloneqq \alpha+\beta,\qquad c\coloneqq |C|=t+2s-R.
\]
The \emph{error graph} $J=G[U]\triangle K_{A,B}$ has $a$ edges inside $A$, $b$ inside $B$ and $m$ missing cross pairs. Write $e=e(J)=a+b+m$, $k=\min(a,b)$ and $\delta_v=d_J(v)$. Define the \emph{core score}
\begin{equation}\label{eq:score-def}
  p(A,B) \coloneqq \alpha\beta - e = e_G(A,B) - a - b - t(|A|+|B|) + t^2.
\end{equation}
A \emph{positive core} is an admissible pair with $p>0$. We select one maximizing $p$, breaking ties by \emph{minimizing} $R$. In the absence of positive cores we call an admissible pair with $p=0$ and $R>0$ a \emph{zero core}. When strict extension costs are needed we choose a zero core \emph{maximizing} $R$.

\begin{lemma}[Local error-degree caps]\label{lem:core-caps}
If $(A,B)$ is a selected positive core (maximizing $p$ and then minimizing $R$), then $\alpha,\beta\ge1$ and
\begin{equation}\label{eq:strict-caps}
  \delta_v \le \beta-1 \quad (v\in A),\qquad \delta_v \le \alpha-1 \quad (v\in B).
\end{equation}
If no positive core exists and $(A,B)$ is any zero core, then $\delta_v\le\beta$ for all $v\in A$ and $\delta_v\le\alpha$ for all $v\in B$.
\end{lemma}

\begin{proof}
Positivity forces $\alpha,\beta\ge1$. For $v\in A$ and $\alpha\ge1$, deletion preserves admissibility and gives
\begin{equation}\label{eq:score-del}
  p(A\setminus\{v\},B) = (\alpha-1)\beta - (e-\delta_v) = p(A,B) - \beta + \delta_v.
\end{equation}
The score falls strictly for a selected positive core by minimality of $R$, and weakly for a zero core. If $\alpha=0$ on a zero core then $e=0$. Interchange the sides for the bounds on $B$.
\end{proof}

\subsection{Neighborhood counting and the degree--triangle bound}
For any simple graph $F$ on a finite vertex set $S$, define
\[
  \Phi(F) \coloneqq \sum_{u\in S} d_F(u)^2 - 3T(F),\qquad
  Z(F) \coloneqq \sum_{u\in S} d_F(u)^2 - 4T(F) = \Phi(F)-T(F),
\]
and for integers $K\ge1$ and $f\ge0$, set
\begin{equation}\label{eq:phi-fn}
  \phi(K,f) \coloneqq \min\bigl\{f(f+1),\; 2Kf,\; Kf+\lfloor f^2/K\rfloor\bigr\}.
\end{equation}

\begin{lemma}[Degree--triangle inequality and equality structure]\label{lem:phi}
Let $F$ be a simple graph with $f$ edges and maximum degree at most $K\ge1$. Then
\begin{equation}\label{eq:phi-bound}
  Z(F) \le \Phi(F) \le \phi(K,f) \le Kf + \frac{f^2}{K}.
\end{equation}
Moreover, if $f>0$ and $Z(F)=Kf+f^2/K$, then $F$ is triangle-free and the open neighborhood $N_F(u)$ of every nonisolated vertex $u$ is an independent vertex cover of $F$.

Consequently, for any selected positive core or any zero core (when no positive core exists), setting $K=\max(\alpha,\beta)>0$, we have
\begin{equation}\label{eq:Z-total}
  Z(J) \le \Phi(J) \le \phi(K,e) \le Re.
\end{equation}
Furthermore, if $\delta_u\le X$ on $A$ and $\delta_v\le Y$ on $B$, then, writing $\Phi(A)=\Phi(G[A])$ and $\Phi(B)=\Phi(G[B])$,
\begin{equation}\label{eq:Z-sides}
  Z(J) \le \Phi(A) + \Phi(B) + 2(X+Y-1)m.
\end{equation}
\end{lemma}

\begin{proof}
Write $d_u=d_F(u)$, let $t_u$ count triangles through $u$ and $f_u$ edges disjoint from $N_F(u)$. The degree sum on $N_F(u)$ counts each incident edge once and each internal edge twice, giving
\begin{equation}\label{eq:nbhd-id}
  \sum_{v\in N_F(u)} d_v = f - f_u + t_u.
\end{equation}
Put $P\coloneqq \sum_{uv\in E(F)} d_u d_v$. Summing $d_u$ times \eqref{eq:nbhd-id} over $u\in S$ and using $d_u\le K$ on $t_u$ gives
\[
  2P = \sum_{u\in S} d_u(f - f_u + t_u) \le 2f^2 + 3KT(F) - \sum_{u\in S} d_u f_u.
\]
Meanwhile, summing $(K-d_u)(K-d_v)\ge0$ over all edges $uv\in E(F)$ yields $K\sum_u d_u^2 \le K^2 f + P$. Combining the two inequalities and subtracting $3KT(F)$ gives
\[
  \Phi(F) \le Kf + \frac{f^2}{K} - \frac32 T(F) - \frac{1}{2K}\sum_{u\in S} d_u f_u.
\]
Also $\sum d_u^2=\sum_{uv\in E(F)}(d_u+d_v)\le f\min(f+1,2K)$. This and integrality give \eqref{eq:phi-bound}. Equality $Z(F)=Kf+f^2/K$ forces $T(F)=0$ and $d_u f_u=0$ for all $u$, so each nonempty neighborhood is an independent vertex cover.

For \eqref{eq:Z-total} use Lemma~\ref{lem:core-caps} and $e\le\alpha\beta=K(R-K)$. For \eqref{eq:Z-sides}, insert the $m$ missing cross pairs into $G[A]\sqcup G[B]$. Each insertion increases the degree-square sum by at most $(2X-1)+(2Y-1)$ and destroys no triangle.
\end{proof}

\subsection{Exact core repair identity}
For $z\in C$ put $M_z=\{v\in U:z\not\sim v\}$, $a_z=|M_z\cap A|$, $b_z=|M_z\cap B|$, $u_z=\min(a_z,b_z)$ and $x_z=|a_z-b_z|$. Give $z$ sign $\varepsilon_z=+1$ (side $A$) if $a_z\ge b_z$ and $-1$ (side $B$) otherwise. Define the extension cost $\ell_z$ and the pair sign $\sigma_{zw}$ by
\begin{equation}\label{eq:ell-sigma}
  \ell_z \coloneqq t + \varepsilon_z(\alpha-\beta) - x_z,
  \qquad \sigma_{zw} \coloneqq \varepsilon_z\varepsilon_w.
\end{equation}
Equivalently, $\ell_z=t+d_A(z)-d_B(z)$ when $\varepsilon_z=+1$ and $\ell_z=t+d_B(z)-d_A(z)$ when $\varepsilon_z=-1$.

For $z\in C$, let $b_z^{\mathrm{mix}}$ count the edges $uv\in E(J)$ that are either internal shadow edges whose endpoints agree in membership of $M_z$, or missing cross edges whose endpoints differ in membership of $M_z$. Put $L\coloneqq t+R$, and define the \emph{exterior pair cost} $f_{zw}$ and \emph{exterior cost functional} $\mathcal{E}(G;A,B)$ by
\begin{equation}\label{eq:ext-functional}
  f_{zw}\coloneqq \begin{cases}
    L-|M_z\triangle M_w| & \text{if } z\sim w,\\
    |M_z\triangle M_w|   & \text{if } z\not\sim w,
  \end{cases}
  \qquad
  \mathcal{E}(G;A,B)\coloneqq \sum_{z\in C}(x_z\ell_z+2tu_z) + \sum_{\{z,w\}\in\binom C2} f_{zw} + O(C).
\end{equation}

\begin{proposition}[Exact core repair identity]\label{prop:core-repair}
For every simple graph $G$ on $N=3t+2s$ vertices and every admissible core $(A,B)$,
\begin{equation}\label{eq:core-repair}
  H_0(G) = (R-2s)\alpha\beta - 2(R-s)e - 2tm + Z(J) - 2\sum_{z\in C} b_z^{\mathrm{mix}} - \mathcal{E}(G;A,B).
\end{equation}
\end{proposition}

\begin{proof}
Replace $G[U]$ by $K_{A,B}$ to form $G'$. First compare $G'$ to the complete tripartite graph on $(A,B,C)$. There only rainbow triples are odd, so $H_0=t(|A||B|+|U|c)-|A||B|c-t^2(N-t)=(R-2s)\alpha\beta$. We compute the change in $O(V)-tM$.

For each $z\in C$, parity flips on core pairs meeting $M_z$ once. Internal pairs become odd and cross pairs become even, so the net cost is
\[
  t(a_z+b_z)+a_z(|A|-a_z)+b_z(|B|-b_z)-a_z(|B|-b_z)-b_z(|A|-a_z)
  =x_z\ell_z+2tu_z.
\]
For a pair $z,w\in C$, let $m'=|M_z\triangle M_w|$. With a third vertex in $U$ the number of odd triples becomes $m'$ for a non-edge and $|U|-m'$ for an edge. Subtracting $t$ in the latter case gives $f_{zw}$ in either case. Triples in $C$ contribute $O(C)$, so $H_0(G')=(R-2s)\alpha\beta-\mathcal{E}$.

Restoring $J$ changes the edge count by $e-2m$. Inside $U$ every triple was even, so the odd count rises by $O_J(U)=(2t+R)e-Z(J)$ by Lemma~\ref{lem:odd-id}. For a fixed $z\in C$, parity flips on the $e$ pairs of $J$, exactly $b_z^{\mathrm{mix}}$ becoming odd. No other triples change. Hence
\[
 H_0(G)-H_0(G')=t(e-2m)-(2t+R)e+Z(J)-\sum_{z\in C}(2b_z^{\mathrm{mix}}-e),
\]
giving \eqref{eq:core-repair} since $c-t-R=-2(R-s)$.
\end{proof}

For a selected positive core or a zero core, \eqref{eq:Z-total} now gives
\begin{equation}\label{eq:zero-bd}
  H_0(G) \le (R-2s)p(A,B) - 2tm - 2\sum_{z\in C} b_z^{\mathrm{mix}} - \mathcal{E}(G;A,B).
\end{equation}

\section{Discharging the Exterior}\label{sec:outer}

\subsection{Extension inequalities}
\begin{lemma}[Subset and weighted extension]\label{lem:outer-weights}
Let $(A,B)$ be either a selected positive core or a zero core in a graph with no positive core. Then for every $S\subseteq C$,
\begin{equation}\label{eq:ext-subset}
  \sum_{z\in S}\ell_z + \sum_{zw\in E(G[S])}\sigma_{zw} \ge 0.
\end{equation}
In particular, $\ell_z\ge0$ for all $z\in C$, and if $(A,B)$ is a maximum-$R$ zero core, then $\ell_z\ge1$ for all $z\in C$. Writing $d\coloneqq t+R/2$, for any real weights $W_z\in[0,d]$ ($z\in C$),
\begin{equation}\label{eq:ext-weighted}
  \sum_{z\in C} W_z\ell_z + \sum_{zw\in E(G[C])}\sigma_{zw}\frac{W_zW_w}{d} \ge 0.
\end{equation}
\end{lemma}

\begin{proof}
Partition $S=S_A\sqcup S_B$ according to $\varepsilon_z=\pm1$. Expanding \eqref{eq:score-def} gives
\[
  p(A\cup S_A,\,B\cup S_B) = p(A,B) - \sum_{z\in S}\ell_z - \sum_{zw\in E(G[S])}\sigma_{zw}.
\]
Maximality of $p$ gives \eqref{eq:ext-subset}. Taking a singleton gives $\ell_z\ge0$, strictly for a maximum-$R$ zero core since equality would increase $R$. Include each $z$ independently with probability $W_z/d$ and multiply the expected inequality by $d$ to obtain \eqref{eq:ext-weighted}.
\end{proof}

\subsection{Unified exterior estimate}
\begin{proposition}[Exterior cost bounds]\label{prop:exterior}
Assume \eqref{eq:ext-subset} holds for an admissible core $(A,B)$ on $N=3t+2s$ vertices ($t\ge1$, $s\ge0$).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \emph{Ordinary bound:} If $d_C(z)\le t-v$ for all $z\in C$ and some real $v\ge0$, then
  \begin{equation}\label{eq:ordinary}
    \mathcal{E}(G;A,B) \ge 2v\sum_{z\in C} u_z.
  \end{equation}
  \item \emph{Fractional small-$R$ bounds:} Put $q\coloneqq\max(1,c-1)$. We have $\mathcal{E}(G;A,B)\ge0$ whenever
  \begin{equation}\label{eq:pay-cases}
    \begin{array}{ll}
    \textup{(i)}   & (\alpha,\beta)=(0,1),\quad q=t+2,\quad \ell_z\ge1\ \text{for all }z\in C,\\
    \textup{(ii)}  & R=2,\quad q=t+1,\\
    \textup{(iii)} & (\alpha,\beta)=(1,4),\quad t\ge2,\quad q=t+2.
    \end{array}
  \end{equation}
  \item \emph{Strict equality at $s=2$:} If $s=2$, $\alpha\le\beta$, $R\ge1$, and $\ell_z\ge1$ for all $z\in C$, then $\mathcal{E}(G;A,B)=0$ implies that $C$ is an independent set completely adjacent to $A\cup B$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $\gamma=2$ in (a) and $\gamma=2t/q$ in (b). Defer (b)(i) for $t\le3$ to Step~4. In every other case $1\le\gamma\le2$. We prove
\begin{equation}\label{eq:ext-unified}
  \mathcal{E}(G;A,B) \ge \sum_{z\in C}\bigl(2t-\gamma d_C(z)\bigr)u_z.
\end{equation}
This gives (a) since $2t-2d_C(z)\ge2v$, and (b) since $d_C(z)\le q$.

\emph{1.\ Point budget and charging.}
Partition $C=C_+\sqcup C_-$ by $\varepsilon_z=\pm1$, and let $n_z$ be the size of the opposite sign class. Call $z\in C$ \emph{selected} if $\ell_z<n_z$, and set
\[
  (W_z,P_z) \coloneqq \begin{cases}
    (\min(x_z,d),\,0) & \text{if } z\text{ is selected},\\
    (0,\,x_z) & \text{if } z\text{ is unselected}.
  \end{cases}
\]
The selection rule gives $W_z\ell_z+P_z n_z\le x_z\ell_z$, hence
\begin{equation}\label{eq:pt-budget}
  x_z\ell_z + 2tu_z \ge W_z\ell_z + P_z n_z + \gamma u_z d_C(z) + \bigl(2t-\gamma d_C(z)\bigr)u_z.
\end{equation}

A selected $z$ has at most $d=t+R/2$ same-sign neighbors. Indeed $d_C(z)\le d$ except possibly in (b)(i), where $c=t+3$ and $n_z>\ell_z\ge1$ leave at most $c-n_z-1\le t$ such neighbors.

For each same-sign edge $ij$ and each opposite-sign vertex $y$, allocate $\lambda_{ij}=\min(W_i,W_j)/d\le1$ as follows. If $y$ is adjacent to both endpoints or neither, charge the odd triple $\{i,j,y\}$, whose unique same-sign pair is $ij$. Otherwise charge the missing pair, say $iy$. A positive charge from $i$'s side requires $i$ selected, so at most $d$ choices of $j$ contribute at most $W_i/d$ each. Including charges from $y$'s side gives at most $W_i+W_y\le x_i+x_y\le |M_i\triangle M_y|=f_{iy}$ by opposite signs. Thus
\begin{equation}\label{eq:q-budget}
  \sum_{\substack{ij\in E(G[C])\\\varepsilon_i=\varepsilon_j}} n_i\lambda_{ij}
  \le O(C) + \sum_{\substack{\{i,y\}\in\binom C2\\\varepsilon_i\neq\varepsilon_y,\,i\not\sim y}} f_{iy}.
\end{equation}
Equal-sign non-edges cost at least zero. The terms $P_z n_z$ cover $P_i+P_j$ on each opposite-sign edge, and $\gamma u_z d_C(z)$ supplies $\gamma(u_i+u_j)$ on every edge. By \eqref{eq:pt-budget}, \eqref{eq:q-budget} and \eqref{eq:ext-weighted}, it remains to prove, for each edge $ij$ with $w=u_i+u_j$,
\begin{equation}\label{eq:edge-tests}
  \begin{aligned}
    f_{ij} + \gamma w + n_i\lambda_{ij} &\ge \frac{W_iW_j}{d} &&\text{if }\varepsilon_i=\varepsilon_j,\\
    f_{ij} + \gamma w + P_i + P_j       &\ge -\frac{W_iW_j}{d} &&\text{if }\varepsilon_i\neq\varepsilon_j.
  \end{aligned}
\end{equation}
Since every discarded term is nonnegative, equality in \eqref{eq:ext-unified} forces equality in \eqref{eq:pt-budget} at every $z\in C$ and in \eqref{eq:edge-tests} on every edge $ij\in E(G[C])$.

\emph{2.\ Equal-sign edge test.}
Assume without loss of generality that $\varepsilon_i=\varepsilon_j=+1$ and $W_i\le W_j$. Put $a_0=|A|=t+\alpha$, $x=x_i$, $y=x_j$. Since $|(M_i\cap A)\triangle(M_j\cap A)|\le a_0-|a_0-x-y-w|$ and $|(M_i\cap B)\triangle(M_j\cap B)|\le w$, subtracting from $L=a_0+\beta$ gives
\begin{equation}\label{eq:same-cost}
  f_{ij} + w \ge \beta + |a_0-x-y-w| \ge \max\{0,\,W_j-\ell_i\},
\end{equation}
since $\ell_i=a_0-\beta-x$ and $W_j\le y$. If $W_i=0$ this suffices. Otherwise $\ell_i<n_i$ and multiplying the last bound by $\lambda_{ij}=W_i/d\le1$ gives $f_{ij}+\gamma w+n_i\lambda_{ij}\ge(\gamma-1)w+\lambda_{ij}W_j$. In both cases the test is strict if $\gamma>1$ and $w>0$.

\emph{3.\ Opposite-sign edge test.}
Assume $\varepsilon_i=+1$, $\varepsilon_j=-1$, and interchange sides if necessary so that $a_0=|A|\le|B|=b_0$ (hence $a_0\le d\le b_0$). Put $x=x_i$, $y=x_j$. The side symmetric-difference estimates give
\begin{align}
  f_{ij} &\ge -t + |a_0-w-x| + |b_0-w-y|, \label{eq:opp-A}\\
  f_{ij} + w &\ge \max\{\alpha-x,\,\beta-y\}, \label{eq:opp-B}
\end{align}
where \eqref{eq:opp-B} uses $|M_i\triangle M_j|\le (x+w)+b_0$ and $|M_i\triangle M_j|\le a_0+(y+w)$. If either endpoint is unselected, \eqref{eq:opp-B} yields the second test of \eqref{eq:edge-tests} using its $P$-credit; if both are selected and one is clipped (necessarily $y>d\ge x$ since $x\le a_0\le d$), then $W_iW_j/d=x$ and \eqref{eq:opp-B} again suffices. Both cases have strict slack whenever $w>0$ and $\gamma>1$.

Suppose now that both endpoints are selected and unclipped ($x,y\le d$). Set $A'\coloneqq a_0-w$ and $B'\coloneqq b_0-w$. Since $u_i,u_j\le a_0$, we have $0\le w\le 2a_0$ and hence $|A'|\le a_0\le d$. Therefore
\[
  xy - A'B' = y(x-A') + A'(y-B') \ge -d\bigl(|a_0-w-x|+|b_0-w-y|\bigr).
\]
Adding this to $d$ times \eqref{eq:opp-A} cancels the absolute values and yields
\[
  d(f_{ij}+\gamma w)+xy
  \ge -td + \gamma dw + (a_0-w)(b_0-w)
  = \chi(w) \coloneqq w^2 - (2-\gamma)dw + \frac{tR}{2} + \alpha\beta.
\]
For $\gamma=2$ this is nonnegative, strictly so for $R>0$. In (b), minimize over nonnegative integers by rounding the vertex to the nearest integer.
\[
  \begin{array}{lccc}
  \toprule
  \text{Fractional row} & \text{Vertex }\frac{2-\gamma}{2}d & \text{Integer minimizer }w_* & \chi(w_*) \\ \midrule
  (\alpha,\beta)=(0,1),\; t\ge4 & 2-\frac{3}{t+2} & 2 & \frac{(t-2)(t-4)}{2(t+2)} \ge 0\\[3pt]
  R=2,\; q=t+1                  & 1               & 1 & t-1+\alpha\beta \ge 0\\[3pt]
  (\alpha,\beta)=(1,4),\; t\ge2 & 2+\frac{1}{t+2} & 2 & \frac{5t}{2}-\frac{4}{t+2} > 0\\ \bottomrule
  \end{array}
\]
This completes the proof of \eqref{eq:edge-tests} and hence of \eqref{eq:ext-unified}.

\emph{4.\ Case (b)(i) for $t\le3$.}
Here $|A|=t$, $|B|=L=t+1$, $c=t+3$. Put $p_z=x_z\ell_z+2tu_z$. On sign $+1$, $\ell_z=t-1-x_z\ge1$ gives $0\le x_z\le t-2\le1$ and $p_z\ge x_z+2tu_z$. On sign $-1$, $1\le x_z\le t$ gives $x_z(t+1-x_z)\ge t$, so $p_z\ge t+2tu_z$. Summing over pairs gives
\[
  (t+2)\mathcal{E}(G;A,B) \ge \sum_{\{i,j\}\in\binom C2}\bigl((t+2)f_{ij}+p_i+p_j\bigr).
\]
On any non-edge, $f_{ij}\ge0$ and $p_i,p_j\ge0$, with equality forcing $M_i=M_j=\emptyset$. On an edge $ij\in E(G[C])$, put $D_{ij}\coloneqq -f_{ij}=|M_i\triangle M_j|-(t+1)$ and $w\coloneqq u_i+u_j$:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Both sign~$+1$:} Here $t\ge2$ and $D_{ij}\le (t+w)-(t+1)=w-1$, so $p_i+p_j-(t+2)D_{ij}\ge 2tw-(t+2)(w-1)>0$.
  \item \emph{Both sign~$-1$:} We have $D_{ij}\le w$ and $p_i+p_j\ge 2t+2tw$, so $p_i+p_j-(t+2)D_{ij}>0$ for $t\ge2$. At $t=1$, sign~$-1$ forces $b_i=a_i+1$ and $b_j=a_j+1$, so $|(M_i\cap B)\triangle(M_j\cap B)|\le 4-(b_i+b_j)=2-w$ and $|M_i\triangle M_j|\le w+(2-w)=2$, giving $D_{ij}\le0$ and $p_i+p_j-(t+2)D_{ij}\ge2>0$.
  \item \emph{Mixed signs ($\varepsilon_i=+1$, $\varepsilon_j=-1$, $x=x_i\le t-2\le1$):} Here $t\ge2$. If $w=0$, then $b_j\le t$ gives $|M_i\triangle M_j|\le x+t$, so $D_{ij}\le x-1\le0$ while $p_i+p_j\ge t+x>0$. If $w\ge1$, then $D_{ij}\le (x+w)+(t+1)-(t+1)=x+w$, giving
  \[
    p_i+p_j-(t+2)D_{ij} \ge t-(t+1)x+(t-2)w.
  \]
  This is positive for $x=0$; for $x=1$ we have $t=3$ and it equals $w-1\ge0$, with equality requiring $x=w=1$ (so $M_i,M_j\neq\emptyset$).
\end{itemize}
Hence $\mathcal{E}\ge0$. At equality a vertex with $M_z\ne\emptyset$ must be adjacent to every other vertex of $C$, each of opposite sign and with nonempty missing set. Any two of those vertices then give strict inequality, a contradiction. Thus all $M_z$ are empty and no edge can occur since it would cost $t+1$.

\emph{5.\ Strict equality in part~(c).}
Assume the hypotheses of (c) and $\mathcal{E}=0$. Since $c=t+4-R$, we are in (a) with $v=0$ for $R\ge3$ and in (b)(i)--(ii) otherwise. After Step~4 we may use \eqref{eq:ext-unified}.

If $u_z>0$, equality forces $\gamma d_C(z)=2t$, so $z$ is adjacent to all other vertices in $C$. For $\gamma>1$, Steps~2--3 force every neighbor $j$ to have opposite sign and to be selected. But then $n_j=1\le\ell_j$. The remaining case $\gamma=1$ has $t=1,R=2,c=3$. For $(\alpha,\beta)=(0,2)$ the condition $\ell_i\ge1$ forces all signs negative. Then $n_i=0$, and equality in \eqref{eq:pt-budget} forces $x_i=0$, impossible. For $(1,1)$ we have $\ell_i=1-x_i\ge1$, so all signs are positive and all $W_i=0$. Any edge at $z$ gives strict inequality by \eqref{eq:same-cost} since $\beta=1$.

Thus all $u_z=0$. For an opposite-sign edge $ij$ with signs $+,-$ and $x=x_i,y=x_j$, we have $f_{ij}=L-x-y$. An unselected endpoint adds its $P$-term, leaving at least $L-y=2\alpha+\ell_j>0$ or $L-x=2\beta+\ell_i>0$. If both are selected, clipping $y$ adds $W_iW_j/d=x$ to the cost, again leaving $L-y>0$. Without clipping, $df_{ij}+xy\ge\chi(0)>0$. Thus equality excludes opposite-sign edges. All pair costs are now nonnegative by \eqref{eq:same-cost} and its symmetric form. From \eqref{eq:ext-functional} and $\ell_z\ge1$ we obtain $x_z=0$, hence $M_z=\emptyset$, for all $z$. Every edge would cost $L>0$, so $C$ is independent.
\end{proof}

\subsection{Total-error and degree-sensitive shadow bounds}
\begin{corollary}[Shadow upper bounds]\label{cor:shadow-upper}
Let $(A,B)$ be a selected positive core of $G$ on $N=3t+2s$ vertices ($t\ge1$, $s\in\{0,1,2\}$) with $R\ge\max(2,2s-1)$. Put
\[
  r\coloneqq h-c=R-s,\qquad
  G_*\coloneqq (r-s)\alpha\beta+s(s-1),\qquad
  H^*\coloneqq H(\Gamma)+2ck.
\]
Then we have the \emph{total-error bound} and the \emph{degree-sensitive bound}:
\begin{align}
  H^* &\le G_* - (r-s)e - 2tm, \label{eq:U1}\tag{$U_1$}\\
  H^* &\le G_* - 2re - 2tm + Z(J). \label{eq:U2}\tag{$U_2$}
\end{align}
\end{corollary}

\begin{proof}
Put $v=R-2s+1\ge0$. Since $d_C(z)\le c-1=t-v$, Proposition~\ref{prop:exterior}(a) gives $\mathcal{E}\ge2v\sum_z u_z$. We claim $b_z^{\mathrm{mix}}+vu_z\ge k$. If $\min(\alpha,\beta)=1$, \eqref{eq:strict-caps} makes one side independent, so $k=0$. Otherwise both caps are at most $R-3\le v$. Choose the side $T$ with $|M_z\cap T|=u_z$. At most $vu_z$ of its internal edges meet $M_z$, and all others contribute to $b_z^{\mathrm{mix}}$. This proves the claim since $e(G[T])\ge k$.

Consequently $2\sum_z b_z^{\mathrm{mix}}+\mathcal{E}\ge2ck$. Substitution into \eqref{eq:core-repair} gives \eqref{eq:U2}, and $Z(J)\le Re$ gives \eqref{eq:U1}.
\end{proof}

\section{Graphs Without a Positive Core}\label{sec:nocore}

\subsection{A shared multipartite inequality}

\begin{lemma}[Complete multipartite shadow bound]\label{lem:multipartite}
Let $G$ be a complete multipartite graph on $N=3t+2s$ vertices ($t\ge1$, $s\in\{0,1,2\}$) with at least two nonempty independent classes. Let $a\ge b\ge1$ be the two largest class sizes, set $c\coloneqq N-a-b$, and let $E_2,E_3$ be the second and third elementary symmetric sums of the remaining class sizes. Then
\begin{equation}\label{eq:mp-bound}
  H_0(G) \le -(a-t)(b-t)(c-t) - \frac{2(a+s)}{3}E_2,
\end{equation}
and hence $H(G)\le s(s-1)-(a-t)(b-t)(c-t)-\frac{2(a+s)}{3}E_2$. In particular:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item If $c>b$, then $H_0(G)\le H(G)<0$.
  \item If $G$ has no positive core, then $H_0(G)\le0$; moreover, if $s>0$ and $H_0(G)=0$, then $G$ admits a zero core.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $e_1,e_2,e_3$ be the elementary symmetric sums of all class sizes; then $M=e_2$, $O(V)=e_3$, and expanding $H_0(G)=te_2-e_3-t^2(e_1-t)$ with respect to $a,b$, and the tail gives
\begin{equation}\label{eq:mp-split}
  H_0(G) = -(a-t)(b-t)(c-t) - (a+b-t)E_2 - E_3.
\end{equation}
Each tail vertex has at least $c-b$ partners in other classes. Each such pair has at least $c-2b$ choices of a third vertex in a different class. Hence $2E_2\ge c(c-b)$ and $3E_3\ge(c-2b)E_2$. Substitution proves \eqref{eq:mp-bound} since $a+b-t+(c-2b)/3=2(a+s)/3$.

For~(i), assume $\delta\coloneqq c-b>0$ (so $c\ge2$ and $c\delta\ge2$). Notice that $(a-t)(t-b)(c-t)\le \frac14\pos{a-t}\delta^2$: for $a\ge t$ this follows from $4(t-b)(c-t)\le(c-b)^2$, while for $a<t$ we have $b<t<c$ and the left-hand side is nonpositive. Using $\pos{a-t}\le a-1$, $\delta\le c$, and $2E_2\ge c\delta$ in \eqref{eq:mp-bound} gives
\[
  3H(G) \le 3s(s-1) + \frac34(a-1)\delta^2 - (a+s)c\delta
  \le 3s(s-1) - \Bigl(s+1+\frac{a-1}{4}\Bigr)c\delta < 0,
\]
since equality $3s(s-1)=(s+1+(a-1)/4)c\delta$ could occur only at $s=2,a=1,c=2,\delta=1$, forcing $N=4$, contrary to $t\ge1$.

For (ii), two classes larger than $t$ would form a positive core, so $b\le t$. By (i) we may assume $c\le b$. Then $a\ge t+2s$ and \eqref{eq:mp-bound} gives $H_0\le0$. Equality with $s>0$ forces $b=t$, so the two largest classes form a zero core.
\end{proof}

\subsection{First rational crossing}
Copying one vertex onto a nonadjacent vertex can introduce a positive core. We follow the scores of the pairs that become positive and stop at their first zero.

\begin{proposition}[First rational crossing]\label{prop:crossing}
Let $G$ be a simple graph on $N=3t+2s$ vertices ($t\ge1$, $s\in\{0,1,2\}$). If $G$ admits no positive core at threshold~$t$, then $H_0(G)\le0$. Moreover, if $s>0$ and $H_0(G)=0$, then $G$ admits a zero core.
\end{proposition}

\begin{proof}
Observe first that if any graph $G$ with no positive core admits a zero core, then choosing a maximum-$R$ zero core with $\alpha\le\beta$ gives $\ell_z\ge1$ on $C$ (Lemma~\ref{lem:outer-weights}) and $\mathcal{E}\ge0$ by Proposition~\ref{prop:exterior} (part~(a) with $v=0$ whenever $s\le1$ or $R\ge3$, case~(b)(i) at $s=2,R=1$, and case~(b)(ii) at $s=2,R=2$), whence \eqref{eq:zero-bd} gives $H_0(G)\le -\mathcal{E}\le 0$.

Suppose for contradiction that the proposition fails. If some graph on $N$ vertices without a positive core has $H_0>0$, pick one maximizing $H_0$; otherwise take the given equality counterexample at $s>0$. In either event, $G$ maximizes $H_0$ subject to having no positive core, satisfies $H_0(G)\ge0$, and admits neither a positive core nor a zero core. An edgeless graph has $H_0=-t^2(N-t)<0$, so Lemma~\ref{lem:multipartite}(ii) shows that $G$ is not complete multipartite.

\emph{1.\ Improving a nonadjacent pair.}
Choose nonadjacent $x,y$ with different neighborhoods, possible since $G$ is not complete multipartite. Give them weights $1+\lambda,1-\lambda$ for $-1\le\lambda\le1$, keeping all others at weight one. Define $H_0(\lambda)=tM(\lambda)-O(\lambda)-t^2(N-t)$ by weighting each edge and odd triple by the product of its vertex weights. The edge sum is affine. Odd triples using both $x,y$ have weight $1-\lambda^2$ and third vertex in $N_G(x)\triangle N_G(y)$. Hence
\[
  H_0(\lambda) = H_0(0) + b_{xy}\lambda + |N_G(x)\triangle N_G(y)|\,\lambda^2
\]
for some constant $b_{xy}$. Swapping $x$ and $y$ if needed to make $b_{xy}\ge0$, we obtain $H_0(\lambda)>H_0(0)\ge0$ for all $\lambda\in(0,1]$. At $\lambda=1$, $H_0(1)=H_0(G_{x\to y})>H_0(G)$, where $G_{x\to y}$ replaces $y$ by a twin of~$x$; by maximality of $G$, $G_{x\to y}$ admits a positive core.

\emph{2.\ Rounding independent copies.}
For any rational $\lambda=j/d\in[0,1]$, form the split graph $G^{(\lambda,d)}$ on $dN$ vertices by replacing each $v\in V$ with $d\,w(v)$ independent twin copies (threshold $dt$, shift $ds$). Triples with repeated labels have even edge count, so $H_0(G^{(\lambda,d)})=d^3 H_0(\lambda)$.

We claim that any positive core $(A',B')$ in $G^{(\lambda,d)}$ rounds to a \emph{whole-label} positive core (all copies of each $v\in V$ placed in the same part among $A',B',C'$). Fix a twin fiber $U_v$ and let $A_0=A'\setminus U_v$, $B_0=B'\setminus U_v$. Assigning $i$ copies of $U_v$ to $A_0$ and $j'$ disjoint copies to $B_0$ changes the algebraic score expression from $p(A_0,B_0)$ by
\[
  i\bigl(d_{B_0}(v)-d_{A_0}(v)-dt\bigr) + j'\bigl(d_{A_0}(v)-d_{B_0}(v)-dt\bigr).
\]
If the larger coefficient is nonnegative, assign all of $U_v$ to that side: the score stays positive and that side stays above $dt$, forcing the other side above $dt$ too. If both coefficients are negative, remove $U_v$ from one side and then the other; positivity of the score keeps both sides above $dt$ at each step. Iterating over all fibers yields a whole-label positive core (and the same applies to $G_{x\to y}$ at $\lambda=1$, ignoring the zero-mass label~$y$).

\emph{3.\ The first positive assignment.}
For disjoint label sets $A,B$, let $\alpha(\lambda)=w(A)-t$, $\beta(\lambda)=w(B)-t$ and define $p_\lambda$ by the weighted edge expression in \eqref{eq:score-def}. All three functions are affine since $x\not\sim y$, with integer endpoint values. Each excess varies by at most one. If a pair is positive at any $\lambda\in(0,1]$, both excesses are therefore nonnegative at both endpoints. Then $p_0\le0$ by hypothesis, so affinity gives $p_1>0$ and the pair is positive at $1$.

Among the nonempty finite family of label pairs positive at $\lambda=1$, pick $(A,B)$ minimizing the zero crossing
\[
  \lambda_* \coloneqq \frac{-p_0(A,B)}{p_1(A,B)-p_0(A,B)} \in [0,1).
\]
At $\lambda_*$, no admissible label pair has positive score, while $p_{\lambda_*}(A,B)=0$. Moreover $x\in A\cup B$ (otherwise $(A,B)$ at $\lambda=1$ would avoid both copies of~$x$ and already form a positive core in $G$); by symmetry assume $x\in A$. Deleting one copy of~$x$ from $A$ at $\lambda=1$ (where $y$ has mass~$0$) produces an admissible pair in $G$ with excesses $\alpha(1)-1\ge0$, $\beta(1)\ge1$. Because $G$ has neither a positive core nor a zero core, \eqref{eq:score-del} gives
\[
  0 > p_1(A,B) - \beta(1) + d_{J_1}(x) \ge 1 - \beta(1),
\]
so $\beta(1)\ge2$, $R(1)=\alpha(1)+\beta(1)\ge3$, and $R(0)\ge2$. The absence of zero cores in $G$ forces $p_0(A,B)<0$, hence $0<\lambda_*<1$. Write $\lambda_*=j/d$ in lowest terms ($d\ge2$). Both excesses are positive at $\lambda_*$ by interpolation; in $G^{(\lambda_*,d)}$, fiber rounding rules out positive cores while $(A,B)$ is a scaled zero core (at threshold $dt$, shift $ds$).

\emph{4.\ Bounding the exterior at $\lambda_*$.}
If $R(0)\ge2s-1$, every exterior label has mass at least $2s-R(\lambda_*)$. Indeed, if $y\in A\cup B$ the masses outside are one and $R(\lambda_*)=R(0)$. Otherwise they are at least $1-\lambda_*$ and $R(\lambda_*)=R(0)+\lambda_*$. Excluding its own twin fiber from the $d(t+2s-R(\lambda_*))$ exterior vertices bounds each exterior degree by $dt$. Proposition~\ref{prop:exterior}(a) gives $\mathcal{E}\ge0$.

If $R(0)<2s-1$, then since $R(0)\ge2$ and $s\le2$, we must have $s=2$ and $R(0)=2$. Since $R(1)\ge3$, necessarily $y\notin A\cup B$, $\alpha(0)=0$, $\alpha(1)=1$, and $\beta(0)=\beta(1)=2$. Increasing the mass of $x\in A$ by~$1$ raises $\alpha\beta$ by $\beta(0)=2$ without reducing $e$, so $p_1-p_0\le2$. Since $p_0\le-1$ and $p_1\ge1$, this forces $p_0=-1$, $p_1=1$, $\lambda_*=1/2$, and $d=2$. In $G^{(1/2,2)}$, the scaled parameters are $t'=2t\ge2$, $(\alpha',\beta')=(1,4)$, and exterior size $2t+3$, so Proposition~\ref{prop:exterior}(b)(iii) gives $\mathcal{E}\ge0$.

In both cases, \eqref{eq:zero-bd} gives $d^3 H_0(\lambda_*)=H_0(G^{(\lambda_*,d)})\le-\mathcal{E}\le0$, contradicting $H_0(\lambda_*)>0$.
\end{proof}

\begin{remark}
The equality clause of Proposition~\ref{prop:crossing} genuinely requires $s>0$: at $s=0$, $K_{t,t,t}$ has $H_0=0$ and no positive core, yet no zero core with $R>0$ (setting $d_i=|A\cap V_i|-|B\cap V_i|$ gives $p=t^2-t(|A|+|B|)+\frac12\sum_i d_i^2-\frac12(\sum_i d_i)^2\le-tR/2<0$ whenever $R>0$).
\end{remark}

\subsection{Excluding equality at \texorpdfstring{$s=2$}{s = 2}}

\begin{lemma}[Bipartite nesting and sinks]\label{lem:bip-sink}
In any $\Cfour$-free orientation of a complete bipartite graph between nonempty independent parts $U_0,W_0$, the out-neighborhoods from $U_0$ into $W_0$ are linearly ordered by inclusion. In particular, $\Gamma[U_0\cup W_0]$ contains both a sink and a source.
\end{lemma}

\begin{proof}
Incomparable neighborhoods give $w\in N^+(u)\setminus N^+(u')$ and $w'\in N^+(u')\setminus N^+(u)$ in $W_0$, forming the induced cycle $u\to w\to u'\to w'\to u$. A vertex of $U_0$ with smallest out-neighborhood is either a sink or points to a sink, since all its out-neighbors receive arcs from all of $U_0$. Reverse arcs for a source.
\end{proof}

\begin{corollary}[No positive core]\label{cor:nocore}
If the shadow of a $\Cfour$-free oriented graph $\Gamma$ on $N=3t+2s$ vertices ($t\ge1$, $s\in\{0,1,2\}$) admits no positive core, then $H(\Gamma)<D_h(\Gamma)+2$.
\end{corollary}

\begin{proof}
Since $H_0\le0$ by Proposition~\ref{prop:crossing}, failure requires $s=2$ and $H_0=D_h=0$. Then every $o_v\in\{t+1,t+2\}$. Two completely adjacent nonempty independent sets cannot leave at most $t$ vertices outside their union, since a sink of the union (Lemma~\ref{lem:bip-sink}) would have out-degree at most $t$.

By Proposition~\ref{prop:crossing}, choose a maximum-$R$ zero core $(A,B)$ ordered with $\alpha\le\beta$. Equality $H_0=0$ in \eqref{eq:core-repair} and \eqref{eq:zero-bd} forces
\[
  m=0,\qquad Z(J)=Re,\qquad \sum_{z\in C} b_z^{\mathrm{mix}}=0,\qquad \mathcal{E}(G;A,B)=0.
\]
If $c>0$, then Proposition~\ref{prop:exterior}(c) makes $C$ independent and completely adjacent to $A\cup B$, so every internal error contributes to $b_z^{\mathrm{mix}}$ and forces $e=0$, whence $\alpha=0$ and $B,C$ are completely adjacent nonempty independent sets leaving $|A|=t$ vertices outside, a contradiction.

If $c=0$, then if $e=0$ the sets $A,B$ themselves are completely adjacent nonempty independent sets leaving $0\le t$ vertices outside. Otherwise $e=\alpha\beta>0$; putting $K=\max(\alpha,\beta)$ gives $Z(J)=Re=Ke+e^2/K$. By the equality clause of Lemma~\ref{lem:phi}, the open neighborhood $S=N_J(u)$ of any nonisolated vertex $u$ of $J$ is an independent vertex cover of $J$. Since $m=0$, $J=G[A]\sqcup G[B]$, so $S$ lies in one side—say $S\subseteq A$—and the opposite side $B$ is independent. Every edge of $J$ meets $S$ and each vertex of $S$ has error degree at most $\beta$, so $\alpha\beta=e\le\beta|S|$ and $|S|\ge\alpha$ (symmetrically $|S|\ge\beta$ if $S\subseteq B$). Thus $S$ and $B$ are completely adjacent nonempty independent sets leaving $|A\setminus S|\le t$ vertices outside, the same contradiction.
\end{proof}

\section{Ferrers Nesting and the Independent-Side Bound}\label{sec:ferrers}

We now turn to directed lower bounds on $D_h(\Gamma)$. Fix disjoint sets $A,B\subseteq V$ with $U=A\cup B$ and exterior $C=V\setminus U$ of size~$c$, and put $r\coloneqq h-c\ge2$. Define
\begin{equation}\label{eq:def-Q}
  g_r(q)\coloneqq \pos{r-q}\pos{r-1-q},\qquad
  Q_r(A,B)\coloneqq \sum_{v\in U} g_r\bigl(o_U(v)\bigr),\qquad
  Q_0(r)\coloneqq \frac{r(r-1)(2r-1)}{3}.
\end{equation}
Since each $v\in U$ sends at most $c=h-r$ arcs to $C$, we have $h-o_v\ge r-o_U(v)$, so $(h-o_v)(h-o_v-1)\ge g_r(o_U(v))$ for every $v\in U$ and hence $D_h(\Gamma)\ge Q_r(A,B)\ge0$.

When $B$ is independent, we fill gaps in the bipartite incidence matrix and charge deviations from nesting to internal arcs of $A$ and missing cross pairs. This is where we use $\Cfour$-freeness.

\begin{theorem}[Independent-side Ferrers bound]\label{thm:ferrers}
Let $\Gamma$ be a $\Cfour$-free oriented graph, and let $A,B\subseteq V$ be disjoint with $|A|\ge r\ge2$ and $B$ independent ($b=0$). Then
\begin{equation}\label{eq:ferrers}
  Q_r(A,B) \ge Q_0(r) - 2(r-1)e.
\end{equation}
\end{theorem}

There is no size restriction on $B$. This matters in Section~\ref{sec:extremizers}.

\subsection{Prefix cuts, column transport, and nesting}
Induction on~$r$ gives the layer-cake decomposition
\begin{equation}\label{eq:layer-cake}
  g_r(q) = 2\sum_{j=0}^{r-1}\pos{j-q},\qquad
  Q_r(A,B) = 2\sum_{j=0}^{r-1} T_j,\qquad
  T_j \coloneqq \sum_{v\in A\cup B}\pos{j-o_U(v)}.
\end{equation}
For $u\in A$ put $M_B(u)=\{w\in B:u\not\sim w\}$ and fill the gaps by setting $F(u)=N_B^+(u)\cup M_B(u)$. Thus $w\in B\setminus F(u)$ exactly when $w\to u$. Write $x_u=o_B(u)$, $m_u=|M_B(u)|$ and $H_u=|F(u)|=x_u+m_u$. Order $A$ by increasing $H_u$, breaking ties arbitrarily. With indices $i(u)$ starting at zero, put $X_j=\{u:i(u)<j\}$. For $w\in B$ and $0\le j<r$ let
\[
  X_w(j)\coloneqq |\{u\in X_j : w\in F(u)\}|,\qquad
  P_w(j)\coloneqq |\{u\in A\setminus X_j : w\to u\}|
\]
count the $1$s above cut~$j$ and the $0$s at or below cut~$j$ in column~$w$.

\begin{lemma}[Prefix cut lower bound]\label{lem:ferrers-cut}
For every $j\in\{0,\dots,r-1\}$,
\begin{equation}\label{eq:cut-j}
  T_j \ge j^2 - \sum_{w\in B}\min\bigl(X_w(j),P_w(j)\bigr)
  + \sum_{u\in X_j} m_u + \sum_{u\in X_j}\pos{x_u-j}
  - \sum_{u\in X_j} o_A(u)\,\ind{x_u<j}.
\end{equation}
\end{lemma}

\begin{proof}
Restrict $T_j$ to $X_j\sqcup B$. For each $u\in X_j$, we have $o_U(u)=x_u+o_A(u)$ and
\[
  \pos{j-x_u-o_A(u)} \ge \pos{j-x_u} - o_A(u)\,\ind{x_u<j} = j - x_u + \pos{x_u-j} - o_A(u)\,\ind{x_u<j}.
\]
Independence gives $o_U(w)=j-X_w(j)+P_w(j)$ on $B$, so $w$ contributes $X_w(j)-\min(X_w(j),P_w(j))$. Add these bounds using $|X_j|=j$ and $\sum_w X_w(j)=\sum_{u\in X_j}(x_u+m_u)$.
\end{proof}

\begin{lemma}[Column transport]\label{lem:bubble}
For any binary sequence $\omega:\{0,\dots,N_A-1\}\to\{0,1\}$ and $0\le r\le N_A$, setting $X(j)=\sum_{i<j}\omega(i)$, $P(j)=\sum_{i\ge j}(1-\omega(i))$, and $L(i)=P(i+1)$,
\begin{equation}\label{eq:bubble}
  \sum_{j=0}^{r-1}\min\bigl(X(j),P(j)\bigr)
  = \sum_{i=0}^{N_A-1}\omega(i)\,\min\bigl(\pos{r-1-i},\,L(i)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Stably sort the zeros above the ones. A one at index $i$ moves down $L(i)$ places, crossing $\min(\pos{r-1-i},L(i))$ of the cuts $0\le j<r$. At cut $j$ the number of ones above the cut drops from $X(j)$ to $\pos{X(j)-P(j)}$, so exactly $\min(X(j),P(j))$ cross. Both sides count the same crossings.
\end{proof}

Applying Lemma~\ref{lem:bubble} to each column $w\in B$ and swapping sums yields, with $k_u\coloneqq\pos{r-1-i(u)}$ and $A_{>u}\coloneqq\{v\in A: i(v)>i(u)\}$,
\begin{equation}\label{eq:col-to-row}
  \sum_{j=0}^{r-1}\sum_{w\in B}\min\bigl(X_w(j),P_w(j)\bigr)
  = \sum_{u\in A}\sum_{w\in F(u)}\min\bigl(k_u,\,o_{A_{>u}}(w)\bigr).
\end{equation}

For $u,v\in A$, let $\mathrm{Inv}(u,v)\coloneqq\{w\in B: u\to w\text{ and }w\to v\}$ be the set of directed $2$-paths from $u$ to $v$ through $B$.

\begin{lemma}[$\Cfour$-free nesting]\label{lem:nesting}
Assume $\Gamma$ is $\Cfour$-free and $B$ is independent. If $u,v\in A$ satisfy $u\not\sim v$ and $H_u\le H_v$, then $|\mathrm{Inv}(u,v)|\le m_v$.
\end{lemma}

\begin{proof}
Take $w\in\mathrm{Inv}(u,v)$ if this set is nonempty. Every $w'\in F(v)\setminus F(u)$ points to $u$ and must lie in $M_B(v)$, since otherwise $u\to w\to v\to w'\to u$ is induced (Figure~\ref{fig:c4}). Thus $\mathrm{Inv}(u,v)\subseteq F(u)\setminus F(v)$ and $H_u\le H_v$ give
\[
  |\mathrm{Inv}(u,v)| \le |F(u)\setminus F(v)| \le |F(v)\setminus F(u)| \le |M_B(v)| = m_v. \qedhere
\]
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  vtx/.style={circle, draw, fill=white, inner sep=1.8pt, font=\small},
  arc/.style={-{Stealth[length=5.5pt]}, thick},
  nonedge/.style={dashed, gray, semithick}
]
  \draw[rounded corners=4pt, fill=blue!4, draw=blue!30] (-2.1,-0.5) rectangle (2.1,0.5);
  \node[font=\footnotesize, blue!50!black, left] at (-2.2,0) {$A$};
  \draw[rounded corners=4pt, fill=green!4, draw=green!35!black] (-2.1,-2.35) rectangle (2.1,-1.35);
  \node[font=\footnotesize, green!40!black, left] at (-2.2,-1.85) {$B$ (indep.)};

  \node[vtx] (u) at (-0.9,0) {$u$};
  \node[vtx] (v) at (0.9,0) {$v$};
  \node[vtx] (w) at (-0.9,-1.85) {$w$};
  \node[vtx] (wp) at (0.9,-1.85) {$w'$};

  \draw[arc] (u) -- (w);
  \draw[arc] (w) -- (v);
  \draw[arc] (v) -- (wp);
  \draw[arc] (wp) -- (u);
  \draw[nonedge] (u) -- (v);
  \draw[nonedge] (w) -- (wp);
\end{tikzpicture}
\caption{Induced $\Cfour$ in Lemma~\ref{lem:nesting} (dashed segments denote non-edges).}
\label{fig:c4}
\end{figure}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:ferrers}}{Theorem 6.1}}
Set $L=r-1$. The active rows $I=X_L$ are exactly those with $k_u>0$. Sum \eqref{eq:cut-j} over $0\le j\le L$ and use \eqref{eq:col-to-row} to get
\begin{equation}\label{eq:ferrers-sum}
  \sum_{j=0}^{L} T_j \ge \sum_{j=0}^{L} j^2
  - \sum_{u\in I}\sum_{w\in F(u)}\min\bigl(k_u,o_{A_{>u}}(w)\bigr)
  + \sum_{u\in I} k_u m_u
  + \sum_{u\in I}\sum_{j=i(u)+1}^{L}\pos{x_u-j}
  - \sum_{u\in I} o_A(u)\pos{L-x_u},
\end{equation}
since at most $\pos{L-x_u}$ cuts $j\in\{i(u)+1,\dots,L\}$ satisfy $j>x_u$.

For each active $u\in I$, let $p_u$ be its number of later neighbors in $A$, and split $F(u)=M_B(u)\sqcup N_B^+(u)$. The gaps contribute at most $k_u m_u$. For $w\in N_B^+(u)$, splitting $A_{>u}$ into neighbors and non-neighbors of~$u$ gives $\min(k_u,o_{A_{>u}}(w))\le \min(k_u,p_u)+o_{\{v>u:\,v\not\sim u\}}(w)$. Summing over $N_B^+(u)$, applying Lemma~\ref{lem:nesting} to every $v>u$ with $v\not\sim u$, and using $x_u\min(k_u,p_u)\le p_u\min(x_u,L)+k_u\pos{x_u-L}$ yields
\begin{equation}\label{eq:ferrers-col}
  \sum_{w\in F(u)}\min\bigl(k_u,o_{A_{>u}}(w)\bigr)
  \le k_u m_u + k_u\pos{x_u-L} + p_u\min(x_u,L) + \sum_{\substack{v>u\\v\not\sim u}} m_v.
\end{equation}
The first two terms on the right of \eqref{eq:ferrers-col} cancel against the positive terms in \eqref{eq:ferrers-sum}, since $\sum_{j=i(u)+1}^L\pos{x_u-j}\ge k_u\pos{x_u-L}$. Each internal edge $uv$ with $u$ earlier and active costs $\min(x_u,L)$ from the column sum, plus the row loss of its tail if active. For $u\to v$ these add to $L$. For $v\to u$ the row loss is at most $\pos{L-H_v}+m_v$, so the cost is at most $L+m_v$ as $x_u\le H_v$. Edges with neither endpoint active cost nothing.

For each $v$, the extra $m_v$ terms come from earlier active out-neighbors of $v$, while the last sum of \eqref{eq:ferrers-col} charges $m_v$ for earlier active non-neighbors. These disjoint sets have total size at most $L$. Hence internal arcs and missing pairs cost at most $La+Lm$.
Substituting into \eqref{eq:ferrers-sum} and noting $e=a+m$ gives
\[
  \sum_{j=0}^{L} T_j \ge \sum_{j=0}^{L} j^2 - L(a+m) = \frac{r(r-1)(2r-1)}{6} - (r-1)e.
\]
Multiplying by~$2$ and using \eqref{eq:layer-cake} establishes Theorem~\ref{thm:ferrers}.\hfill\qedsymbol

\subsection{A single neighborhood in the error graph}

\begin{lemma}[One-neighborhood averaging]\label{lem:one-nbhd}
Suppose $\Gamma$ is $\Cfour$-free, $|A|,|B|\ge r=h-c\ge2$, one side is independent, $e>0$, and $\Delta(J)\le X$. Then there exist integers $1\le q\le X$ and $f\ge0$ such that
\begin{equation}\label{eq:one-nbhd-Z}
  5q\,Z(J) \le 2e\bigl(2q^2 + 3(e-f)\bigr),
\end{equation}
and, whenever $r-q\ge2$,
\begin{equation}\label{eq:one-nbhd-D}
  D_h(\Gamma) \ge Q_0(r-q) - 2(r-q-1)f.
\end{equation}
\end{lemma}

\begin{proof}
For $v\in U$, put $q_v\coloneqq d_J(v)$ and let $f_v$ count the edges of $J$ with both endpoints outside the open neighborhood $N_J(v)$. Summing \eqref{eq:nbhd-id} over $v\in U$ gives $\sum_{v\in U}(e-f_v) = \sum_{v\in U} q_v^2 - 3T(J)$, whence
\[
  \sum_{v\in U}\bigl(2q_v^2 + 3(e-f_v)\bigr) = 5\sum_{v\in U} q_v^2 - 9T(J) = 5Z(J) + 11T(J) \ge 5Z(J).
\]
Isolated vertices contribute zero. Since $\sum_v q_v=2e>0$, some $v$ with $q_v>0$ satisfies \eqref{eq:one-nbhd-Z} with $q=q_v$, $f=f_v$. Move $N_J(v)$ to the exterior. Both sides retain size at least $r-q$, one is still independent, and exactly $f$ errors remain. For $r-q\ge2$, Theorem~\ref{thm:ferrers} with exterior size $c+q$ now gives \eqref{eq:one-nbhd-D}.
\end{proof}

\section{Directed Symmetrization}\label{sec:clone}

To remove the independence assumption, we merge adjacent classes of twins in $B$. The term $\Phi(B)$ pays for the resulting variation in out-degrees.

\begin{theorem}[General-core directed bounds]\label{thm:clone}
Let $\Gamma$ be a $\Cfour$-free oriented graph, and let $A,B\subseteq V$ be disjoint with $|A|,|B|\ge r\ge2$. Then
\begin{align}
  Q_r(A,B) &\ge Q_0(r) - 2(r-1)e - (|A|-2)b - \Phi(B), \label{eq:D1}\tag{$D_1$}\\
  Q_r(A,B) &\ge Q_0(r) - 2(r-1)e - (|A|+|B|-2)b. \label{eq:D0}\tag{$D_0$}
\end{align}
By symmetry, the analogous inequalities hold with $(A,a,\Phi(A))$ and $(B,b,\Phi(B))$ interchanged.
\end{theorem}

For $\pi:V\to V$ let $x\to y$ in the pullback $\Gamma_\pi$ when $\pi(x)\to\pi(y)$ in $\Gamma$. It is oriented and $\Cfour$-free. Indeed, in a directed four-cycle consecutive images differ by irreflexivity and opposite images by asymmetry, so an induced cycle would project to one in $\Gamma$.

Define the normalized potential
\begin{equation}\label{eq:clone-pot}
  \Psi(\Gamma') \coloneqq Q_r(\Gamma';A,B) + 2(r-1)e(\Gamma') + (|A|-2)b(\Gamma') + \Phi(\Gamma'[B]),
\end{equation}
so \eqref{eq:D1} reads $\Psi(\Gamma)\ge Q_0(r)$. We first note the edge-neighborhood formula
\begin{equation}\label{eq:phi-union}
  \Phi(F) = \sum_{xy\in E(F)} |N_F(x)\cup N_F(y)|
\end{equation}
for any simple graph $F$: indeed, summing $d_x+d_y$ over $E(F)$ gives $\sum_x d_x^2$, while subtracting $|N_F(x)\cap N_F(y)|$ subtracts each triangle three times.

\begin{proof}[Proof of Theorem~\ref{thm:clone}]
We prove $\Psi(\Gamma_\pi)\ge Q_0(r)$ by induction on $|\pi(B)|$. If $\pi(B)$ is independent, $b=\Phi(B)=0$ in the pullback and Theorem~\ref{thm:ferrers} applies.

Otherwise choose an arc $u_0\to v_0$ in $\pi(B)$. Let $U,W$ be the respective fibers in $B$, of sizes $u,v$, and write $B'=B\setminus(U\cup W)$. Remap $U\cup W$ to $u_0$ or $v_0$ with probabilities $u/(u+v)$ and $v/(u+v)$, leaving all other images fixed. Either choice decreases $|\pi(B)|$. It suffices to show $\mathbb E[\Delta\Psi]\le0$.

Let $S$ be the number of vertices in $A\cup B'$ sending arcs to exactly one of $U,W$ in $\Gamma_\pi$, and let $n$ be the number of vertices in $B'$ adjacent to at least one of $U,W$; clearly $S\le |A|+n$. We compute the expected change of each term in $\Psi$:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Dispersion.} Since $g_r(q+1)-g_r(q)=-2\pos{r-1-q}$, the function $g_r(q)-q^2$ is discretely concave. Each of the $S$ affected vertices outside $U\cup W$ keeps its mean out-degree and gains variance $uv$, hence has $\mathbb E[\Delta g_r]\le uv$. All others outside the two fibers keep their out-degrees. If the two types send $p_U,p_W$ arcs per vertex to $A\cup B'$, their total cost changes in expectation from $u g_r(p_U+v)+v g_r(p_W)$ to $u g_r(p_U)+v g_r(p_W)$. The difference is at most $2(r-1)uv$, giving
  \[
    \mathbb{E}[\Delta Q_r] \le uv\bigl(S + 2(r-1)\bigr).
  \]
  \item \emph{Error counts $e$ and $b$:} Edges incident to $A\cup B'$ vary affinely in expectation, while all $uv$ arcs from $U$ to $W$ disappear, giving $\mathbb{E}[\Delta e]=\mathbb{E}[\Delta b]=-uv$.
  \item \emph{Neighborhoods.} In \eqref{eq:phi-union}, an edge inside $B'$ retains its expected union size by linearity. For an edge from $z\in B'$ into $U\cup W$, the union contains both fibers before the move, since $U$ and $W$ are completely adjacent. Afterwards $z$ sees the entire merged fiber whenever the edge exists. The contribution inside $B'$ depends only on the endpoint type, whose expected multiplicity is unchanged. Thus only the $uv$ disappearing edges between $U$ and $W$ matter. Each had union size $u+v+n$, so
  \[
    \mathbb{E}[\Delta\Phi(B)] = -uv(u+v+n).
  \]
\end{itemize}
Combining the three estimates with $S\le |A|+n$ gives
\[
  \mathbb{E}[\Delta\Psi] \le uv\bigl(S + 2(r-1) - 2(r-1) - (|A|-2) - (u+v+n)\bigr)
  \le uv(2-u-v) \le 0,
\]
since $u,v\ge1$. Choosing a nonincreasing outcome completes the induction, and taking $\pi=\mathrm{id}$ yields \eqref{eq:D1}. Finally, \eqref{eq:phi-union} gives $\Phi(B)\le |B|\,b$, which turns \eqref{eq:D1} into \eqref{eq:D0}.
\end{proof}

\section{Completing the Proof}\label{sec:closure}

Assume now that $\Gamma$ is a $\Cfour$-free oriented graph on $N=3t+2s$ vertices ($t\ge1$, $s\in\{0,1,2\}$) admitting a positive core. Take a selected positive core $(A,B)$, ordered so that $1\le\alpha\le\beta$, with
\[
  R=\alpha+\beta=r+s,\qquad t=r-s+c,\qquad h=r+c,\qquad N=3r-s+3c.
\]

\subsection{Arc-deficit bounds and degenerate regimes}
Put $\Delta\coloneqq hN-M$ and $\delta_0\coloneqq r(3r-s)-(r-s+\alpha)(r-s+\beta)-e$. Counting core arcs exactly and bounding $e_G(U,C)\le(2t+R)c$ and $e_G(C)\le\binom c2$ yields $M\le(t+\alpha)(t+\beta)+e-2m+(2t+R)c+\binom c2$. Substituting $t=r-s+c$ and $\alpha+\beta=r+s$ gives
\begin{equation}\label{eq:delta-lb}
  2\Delta \ge 2\delta_0 + c(2s+1-c) + 4m,\qquad
  2\delta_0 = r^2 - s^2 + 2p + (\alpha-\beta)^2.
\end{equation}
Writing $y_v\coloneqq h-o_v$, we have $\sum_v y_v=\Delta$ and $\sum_v y_v^2=D+\Delta$. Summing $(y_v-\lambda)^2\ge0$ for any real $\lambda$ and $(y_v-l)(y_v-l-1)\ge0$ for any integer $l\ge0$ yields the continuous and integer dispersion tangents
\begin{equation}\label{eq:tangents}
  D \ge (2\lambda-1)\Delta - N\lambda^2,\qquad
  D \ge l\bigl(2\Delta - N(l+1)\bigr).
\end{equation}

We dispose first of the three short regimes with $r<2$ or an undersized side:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{$r=0$:} Since $R=r+s\ge2$ and $s\le2$, this forces $s=2$, $\alpha=\beta=1$, $e=0$, and $c=t+2$. Proposition~\ref{prop:exterior}(b)(ii) and \eqref{eq:core-repair} yield $H_0\le-2$, so $H\le0$.
  \item \emph{$r=1$:} Here $R=1+s\ge\max(2,2s-1)$, so \eqref{eq:U1} gives $H\le(1-s)p+s(s-1)\le1<D+2$.
  \item \emph{$r\ge2$ with $|A|<r$:} Since $|A|=t+\alpha=r-s+c+\alpha$, this requires $\alpha+c<s$, forcing $s=2$, $c=0$, $\alpha=1$, $\beta=r+1$, and $r\ge3$ (as $t=r-2\ge1$). Then $N=3r-2$, $M=(r-1)(2r-1)+e-2m$, and $\Delta=r^2+r-1-e+2m$. Applying the integer tangent in \eqref{eq:tangents} at $l=1$ and subtracting \eqref{eq:U1} yields
  \[
    D - H \ge (r-1)(r-2) + (r-4)e + 2rm,
  \]
  which is nonnegative for $r\ge4$, and at least $-1$ at $r=3$ since $e<\alpha\beta=4$.
\end{itemize}

Henceforth $|B|\ge|A|\ge r\ge2$. Set $D_{\mathrm{base}}\coloneqq Q_0(r)-2(r-1)e$ and $D^*\coloneqq D+2ck$. Since $|U|=3r-s+2c$, applying Theorem~\ref{thm:clone} in both orders and $D\ge Q_r(A,B)$ gives
\begin{align}
  D^* &\ge D_{\mathrm{base}} - (3r-s-2)k, \label{eq:sd0}\\
  D &\ge D_{\mathrm{base}} - \min\bigl\{(t+\beta-2)a+\Phi(A),\;(t+\alpha-2)b+\Phi(B)\bigr\}. \label{eq:sd1}
\end{align}

\subsection{Large cores (\texorpdfstring{$r\ge15$}{r >= 15})}
A possible counterexample must have enough errors to weaken the Ferrers bound; keeping the two internal degree bounds separate saves at least $Rk/2$ over the estimate $H^*\le(r-s)p+s(s-1)$ obtained by dropping the missing-edge penalty in \eqref{eq:U1}, and forces the exterior $C$ to be small.

\begin{proposition}[Large-core closure]\label{prop:large}
For every $s\in\{0,1,2\}$, if the selected positive core satisfies $\min(|A|,|B|)\ge r\ge15$, then $H(\Gamma)<D_h(\Gamma)+2$.
\end{proposition}

\begin{proof}
\emph{1.\ The saving from the two sides.}
Since $k\le a\le\alpha\beta-k$ and $2k\le e<\alpha\beta$, we have $a(\alpha\beta-a)\ge k(\alpha\beta-k)\ge\frac12 k\alpha\beta$. Applying Lemma~\ref{lem:phi} to $G[A]$ and $G[B]$ with the weak caps $\beta,\alpha$ gives
\[
  \Phi(A) \le \beta a + \frac{a^2}{\beta} = Ra - \frac{a(\alpha\beta-a)}{\beta} \le Ra - \frac{\alpha k}{2},
  \qquad
  \Phi(B) \le Rb - \frac{\beta k}{2}.
\]
Substituting these and \eqref{eq:Z-sides} (with weak caps $X=\beta, Y=\alpha$) into \eqref{eq:U2} yields
\[
  H^* \le (r-s)p + s(s-1) - \frac{Rk}{2} - (r-3s+2+2c)m.
\]
Suppose for contradiction that $H\ge D+2$. Since $s(s-1)\le2$ and $r-3s+2+2c>0$, setting $A_0\coloneqq r-s$ gives
\begin{equation}\label{eq:large-core-pair}
  2D + (R+4c)k \le 2A_0 p,\qquad 4(p+2k) \le R^2,
\end{equation}
where the second bound uses $p+2k\le p+e=\alpha\beta\le R^2/4$.

\emph{2.\ Bounding the exterior.}
Introduce the surplus polynomial
\[
  F \coloneqq 6\bigl(Q_0(r)-2(r-1)R^2/4\bigr) = (r-1)(r^2-6rs-2r-3s^2),
\]
which is strictly positive for all $r\ge15$ and $s\in\{0,1,2\}$ (since $r^2-6rs-2r-3s^2\ge r^2-14r-12>0$, whereas $F(14,2)=-156$). Put $K\coloneqq 5r-3s-4$. Substituting $e\le R^2/4-p$ into \eqref{eq:sd0} and combining with $D+2ck\le A_0p-Rk/2$ from \eqref{eq:large-core-pair} yields
\[
  F + 6(R-2)p \le 3Kk.
\]
Set $L\coloneqq 6(R-2)R^2+4F$ and $U_0\coloneqq 3KR^2-8F$. Multiplying by $R^2$ and using $FR^2\ge 4F(p+2k)$ gives $Lp\le U_0 k$; in particular $k>0$. Define
\[
  j\coloneqq 2r+13s,\qquad B_0\coloneqq j+4A_0=6r+9s,\qquad c_*\coloneqq \frac{r+12s}{4}.
\]
As verified in Table~\ref{tab:sign-cert}, $jL>2A_0 U_0$, hence $2A_0p<jk$. Since $R+4c_*=j$, combining this with \eqref{eq:large-core-pair} and $D\ge0$ yields
\begin{equation}\label{eq:c-bound}
  0 \le c < c_* \le \frac{13r}{20},\qquad 4B_0 p \le jR^2,
\end{equation}
using $4B_0 p = 4jp + 16A_0 p < 4j(p+2k)\le jR^2$ for the second inequality.

\emph{3.\ A tangent to the dispersion.}
Choose $\lambda\coloneqq (r-c)/5$, which leaves a cubic in $c$ and an affine function of $p$. On \eqref{eq:c-bound} we have $2\lambda-1 = (2r-2c-5)/5 > 0$. Define
\begin{align*}
  I(c) &\coloneqq 5\bigl(2(r-c)-5\bigr)\bigl(r^2-s^2+c(2s+1-c)\bigr) - 2(3r-s+3c)(r-c)^2,\\
  W(c) &\coloneqq j\bigl(10(2(r-c)-5)-50A_0\bigr) + 50A_0(R+4c),\\
  E(c) &\coloneqq j\,I(c) + W(c)\,p.
\end{align*}
Applying \eqref{eq:large-core-pair}, the continuous tangent in \eqref{eq:tangents}, and \eqref{eq:delta-lb} (dropping $(\alpha-\beta)^2+4m\ge0$) gives
\begin{equation}\label{eq:E-neg}
  0 \ge 50j\Bigl(D - A_0 p + \frac{R+4c}{2}k\Bigr) \ge E(c) + 25(R+4c)(jk-2A_0 p) > E(c).
\end{equation}

\emph{4.\ Cubic chord and endpoints.}
Direct expansion verifies the exact chord identity
\begin{equation}\label{eq:chord}
  E(c) - \frac{(c_*-c)E(0)+cE(c_*)}{c_*} = j\,c(c_*-c)(3r+6s-15-4c).
\end{equation}
On $0\le c<c_*$, the final factor satisfies $3r+6s-15-4c > 2r-6s-15\ge3$. Meanwhile, the two endpoints factor as
\begin{align*}
  R^2 E(0) &= (jR^2-4B_0 p)\,I(0) + p\,\bigl(4B_0 I(0)+R^2 W(0)\bigr),\\
  16 E(c_*) &= j\,\bigl(16 I(c_*) + 80(3r-12s-10)p\bigr).
\end{align*}
Since $3r-12s-10\ge11$, $jR^2-4B_0 p\ge0$, and every polynomial in Table~\ref{tab:sign-cert} is strictly positive for $r\ge15$, both $E(0)$ and $E(c_*)$ are nonnegative. Hence \eqref{eq:chord} yields $E(c)\ge0$, contradicting \eqref{eq:E-neg}.
\end{proof}

\begin{table}[ht]
\centering\footnotesize
\caption{Coefficients in ascending powers of $x=r-15\ge0$ for the six polynomials appearing in Proposition~\ref{prop:large}. Every entry is strictly positive.}\label{tab:sign-cert}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llll@{}}
\toprule
Polynomial & $s=0$ & $s=1$ & $s=2$ \\ \midrule
$F$ & $2730,\,587,\,42,\,1$ & $1428,\,410,\,36,\,1$ & $42,\,227,\,30,\,1$ \\
$L$ & $28470,\,6038,\,426,\,10$ & $27216,\,5864,\,420,\,10$ & $26178,\,5702,\,414,\,10$ \\
$jL-2A_0U_0$ & $71550,\,33840,\,4908,\,288,\,6$ & $27888,\,26520,\,4524,\,282,\,6$ & $9474,\,21756,\,4200,\,276,\,6$ \\
$I(0)$ & $7875,\,1950,\,155,\,4$ & $8200,\,2000,\,157,\,4$ & $8275,\,2030,\,159,\,4$ \\
$16I(c_*)$ & $72750,\,19925,\,1680,\,45$ & $42856,\,15417,\,1506,\,45$ & $13138,\,11053,\,1332,\,45$ \\
$4B_0I(0)+R^2W(0)$ & $1991250,\,688500,\,84600,$ & $1160800,\,551360,\,77382,$ & $294650,\,406440,\,69848,$ \\
                    & $\quad 4460,\,86$ & $\quad 4342,\,86$ & $\quad 4224,\,86$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Finite cores (\texorpdfstring{$2\le r\le14$}{2 <= r <= 14})}

\begin{proposition}[Finite-core closure]\label{prop:finite}
For every $s\in\{0,1,2\}$, if $2\le r\le14$ and the selected positive core satisfies $\min(|A|,|B|)\ge r$, then $H(\Gamma)<D_h(\Gamma)+2$.
\end{proposition}

\begin{proof}
Suppose $D^*+2\le H^*$. For $1\le\alpha\le\lfloor(r+s)/2\rfloor$ put $\beta=r+s-\alpha$ and $K_0=3r-s-2$. Lemma~\ref{lem:core-caps} gives error-degree caps $X=\max(1,\beta-1)$ on $A$ and $Y=\max(1,\alpha-1)$ on $B$, with $X\ge Y$. Write
\[
  P=G_*-(r-s)e,\quad z=G_*-2re,\quad V_0=z+\phi(X,e),\quad \bar U=\min(P,V_0),\quad L_0=\max(0,D_{\mathrm{base}}).
\]
By \eqref{eq:U1}, \eqref{eq:U2} and Lemma~\ref{lem:phi}, $D^*+2\le \bar U$. Comparing \eqref{eq:sd0} with $P$ and using $2k\le e<\alpha\beta$ gives
\begin{equation}\label{eq:fin-e}
  \max\left(0,\,\left\lceil\frac{2(Q_0(r)-G_*+2)}{5r+s-6}\right\rceil\right) \le e \le \alpha\beta-1.
\end{equation}

\emph{Independent side ($k=0$).}
Here $D^*=D\ge L_0$, so we need only consider rows $(s,r,\alpha,e)$ with $\bar U\ge L_0+2$. In all such rows $e>0$ and $j=r-q\ge2$ for every $1\le q\le X$. For the $q,f$ of Lemma~\ref{lem:one-nbhd}, \eqref{eq:one-nbhd-D} and $D\le V_0-2$ imply
\[
  f\ge f_{\min}(q)=\max\left(0,\left\lceil\frac{Q_0(j)-V_0+2}{2(j-1)}\right\rceil\right).
\]
Since $Z(J)\ge L_0+2-z$ by \eqref{eq:U2}, the following check for every such $q$ contradicts \eqref{eq:one-nbhd-Z}.
\begin{equation}\label{eq:fin-nbhd}
  2e\bigl(2q^2+3(e-f_{\min}(q))\bigr)<5q(L_0+2-z).
\end{equation}

\emph{Positive splits ($k>0$).}
From \eqref{eq:sd0} and $D^*+2\le \bar U$ we get
\begin{equation}\label{eq:fin-k}
  k_0\coloneqq\max\left(1,\left\lceil\frac{D_{\mathrm{base}}-\bar U+2}{K_0}\right\rceil\right)\le k\le\lfloor e/2\rfloor.
\end{equation}
We first test the whole interval. Whenever $D+2ci+2\le W$ for an integer $i\ge1$, we have $W\ge2$ and $0\le c\le b_*=\lfloor(W-2)/(2i)\rfloor$. Set $l=\max(0,\lfloor\delta_0/(3r-s)\rfloor)$. By \eqref{eq:delta-lb} and \eqref{eq:tangents},
\[
  D+2ci\ge l\bigl(2\delta_0-(3r-s)(l+1)\bigr)+c\bigl(2i+l(2s-2-3l-c)\bigr).
\]
The right side is concave in $c$, so its minimum lies at an endpoint. Thus a necessary condition is
\begin{equation}\label{eq:fin-c}
  W\ge 2+l\bigl(2\delta_0-(3r-s)(l+1)\bigr)+\min\{0,\,b_*\bigl(2i+l(2s-2-3l-b_*)\bigr)\}.
\end{equation}
Since $c\ge0$, we have $D+2ck_0+2\le D^*+2\le \bar U$. If $\bar U<2$ or \eqref{eq:fin-c} fails at $(i,W)=(k_0,\bar U)$, we exclude every positive split in the row.

For the surviving splits we sharpen both bounds. We have $X+Y-1-t\le1$. Indeed, for $\alpha\ge2$ the left side is $2s-3-c$. For $\alpha=1<\beta$ it is $2s-2-c\le s-1$ since $|A|\ge r$, and for $\alpha=\beta=1$ it is $1-t$. Also $\phi(x,f+m)\ge\phi(x,f)+2m$ for integers $x\ge1$, $f,m\ge0$, by \eqref{eq:phi-fn}. Thus in \eqref{eq:U2} and \eqref{eq:Z-sides} we can absorb the contribution $2(X+Y-1-t)m$ by adding $m$ to the larger internal edge count. On the side with $k$ edges, $\Phi\le2Xk$. Using \eqref{eq:sd0} and adding $2ck$ to \eqref{eq:sd1} gives
\begin{align*}
  \max(0,B_k)+2 &\le D^*+2\le U_k,\\
  B_k&=D_{\mathrm{base}}-\min(K_0,r-s+\beta-2+2X)k,\\
  U_k&=\min\bigl(P,\,z+\max\{\phi(X,k)+\phi(Y,e-k),\,\phi(Y,k)+\phi(X,e-k)\}\bigr).
\end{align*}
Each split either has $U_k<\max(0,B_k)+2$ or fails \eqref{eq:fin-c} at $(i,W)=(k,U_k)$. Lean checks all $39$ pairs $(s,r)$ by kernel reduction. Table~\ref{tab:finite-summary} gives the counts.
\end{proof}

\begin{table}[ht]
\centering\footnotesize
\caption{Finite checks for $2\le r\le14$. Candidates satisfy \eqref{eq:fin-k}. Individual tests count splits left after the row test. The last column counts those needing a second tangent test.}\label{tab:finite-summary}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$s$ & Rows & Rows using \eqref{eq:fin-nbhd} & Candidates & Individual tests & Second tangent \\ \midrule
$0$ & $214$ & $0$ & $759$ & $1$ & $0$ \\
$1$ & $428$ & $0$ & $2{,}409$ & $28$ & $3$ \\
$2$ & $731$ & $12$ & $5{,}817$ & $350$ & $71$ \\ \midrule
Total & $1{,}373$ & $12$ & $8{,}985$ & $379$ & $74$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
The small orders were settled in Section~\ref{sec:reduction} and attainment in Section~\ref{sec:intro}. For all other orders we need $H<D+2$ by Proposition~\ref{prop:global-red}. Corollary~\ref{cor:nocore} handles shadows without a positive core. For a selected positive core with $\alpha\le\beta$, the short cases above and Propositions~\ref{prop:large} and~\ref{prop:finite} exhaust the possibilities.
\end{proof}

\section{Extremizers and Stability}\label{sec:extremizers}

\subsection{Nonuniqueness of extremal orientations and \texorpdfstring{$3$}{3}-graphs}

\begin{proposition}[Nonuniqueness]\label{prop:nonunique}
For every $N\ge4$, there exist nonisomorphic $\Cfour$-free oriented graphs attaining $2|\FDF(\Gamma)|=B_N$. For every $N\ge9$, their $3$-graphs $\FDF(\Gamma)$ are also nonisomorphic.
\end{proposition}

\begin{proof}
Reverse a triangle $X_0\to Y_0\to Z_0\to X_0$ in the balanced construction $X\to Y\to Z\to X$, with $|X|\ge|Y|\ge|Z|$. The shadow and out-degrees are unchanged, hence so is $|\FDF|$ by \eqref{eq:fdf-D-odd}. An induced $\Cfour$ would need two reversed arcs between the same two parts. For $N\ge4$, any $X'\in X\setminus\{X_0\}$ now gives a transitive triangle $Z_0\to X'\to Y_0$, $Z_0\to Y_0$, whereas originally every triangle was cyclic.

For $N\ge9$ each part has at least three vertices. Two vertices are \emph{twins} if replacing one by the other in a triple containing just one of them preserves membership in $\FDF$. Originally every vertex had a twin in its part. After reversal $X_0$ has none. Indeed, given $w\ne X_0$, take unmarked vertices $X',Y',Z'$ in the respective parts, avoiding $w$. By \eqref{eq:fdf-def}, the following pairs distinguish $X_0$ from $w$. The last two columns record membership in $\FDF$ after adjoining the indicated vertex.
\[
  \begin{array}{c@{\qquad}c@{\qquad}cc}
  \toprule
  \text{Candidate} & \text{Pair} & X_0 & w\\ \midrule
  w\in X\setminus\{X_0\} & X',Z_0 & 1 & 0\\
  w\in Y & X',Y' & 1 & 0\\
  w\in Z & X',Z' & 0 & 1\\ \bottomrule
  \end{array}
\]
Thus the triple systems are nonisomorphic.
\end{proof}

\subsection{Dense equality, Ferrers nesting, and local stability}
Put $n=\lfloor N/3\rfloor$, $M_*=\lfloor N^2/3\rfloor$, let $S_1$ count the unordered triples spanning exactly one shadow edge, and write $D_q(z)\coloneqq\sum_{v\in V}(q-z_v)(q-z_v-1)$.

\begin{proposition}[Dense-regime equality]\label{prop:dense}
Let $\Gamma$ be any oriented graph (not assumed $\Cfour$-free) on $N\ge0$ vertices with $M\ge M_*$. Then $2|\FDF(\Gamma)|\le B_N$. Equality forces $M=M_*$, every $o_v\in\{n,n+1\}$, and a complete multipartite shadow whose parts all have size $n$ or $n+1$.
\end{proposition}

\begin{proof}
Counting the third vertex relative to the endpoints of the unique edge gives $S_1=NM-\sum_v d_v^2+3T$. Combining this with \eqref{eq:odd-id} and \eqref{eq:fdf-D-odd} yields the degree-centered defect identity (extending Lemma~1 of \cite{FonDerFlaass1988}):
\begin{equation}\label{eq:dense}
  3\bigl(B_N-2|\FDF(\Gamma)|\bigr) = 3D_{n+1}(o) + D_{N-n}(d) + 4S_1 + (2n+4)(M-M_*).
\end{equation}
When $M\ge M_*$, every term is nonnegative. Equality forces $M=M_*$, $o_v\in\{n,n+1\}$, $d_v\in\{N-n-1,N-n\}$, and $S_1=0$. Vanishing of $S_1$ makes nonadjacency (with equality) transitive, so the shadow is complete multipartite with part sizes $N-d_v\in\{n,n+1\}$.
\end{proof}

For a part labeling $p:V\to I$, call $\Gamma$ \emph{Ferrers-nested} if vertices in the same part have comparable out-neighborhoods in each fixed part.

\begin{proposition}[Ferrers nesting equivalence]\label{prop:nesting}
Let $\Gamma$ have complete multipartite shadow with part labeling $p:V\to I$. Then $\Gamma$ is $\Cfour$-free if and only if $\Gamma$ is Ferrers-nested relative to~$p$. Moreover, if $p:V\to\{0,1,2\}$ is balanced, then $\Gamma$ is $\Cfour$-free and extremal if and only if $\Gamma$ is Ferrers-nested relative to~$p$ and every vertex has out-degree $h-1$ or~$h$.
\end{proposition}

\begin{proof}
An induced $\Cfour$ uses two vertices from each of two parts. Thus the first claim follows from Lemma~\ref{lem:bip-sink} and its proof. On a balanced tripartite shadow $H=0$ by direct substitution, so equality in \eqref{eq:exact} is equivalent to $D_h=0$ by \eqref{eq:fdf-H-D}.
\end{proof}

\begin{proposition}[Local quadratic stability and shadow rigidity]\label{prop:rigidity}
Let $\Gamma$ be any oriented graph (not assumed $\Cfour$-free) on $N\ge0$ vertices, let $p:V\to\{0,1,2\}$ be a balanced tripartition with complete tripartite graph $H_p$, and let $E\coloneqq G\triangle H_p$ be the edit graph, with degrees $\delta_v=d_E(v)$. Then
\begin{equation}\label{eq:perturbation}
  B_N - 2|\FDF(\Gamma)| \ge D_h(\Gamma) + \sum_{v\in V}\delta_v(t-\delta_v) + 4T(E).
\end{equation}
In particular, $\delta_v\le t$ for all~$v$ implies $2|\FDF(\Gamma)|\le B_N$, and $\delta_v<t$ for all~$v$ together with $2|\FDF(\Gamma)|=B_N$ forces $E=\emptyset$.
\end{proposition}

\begin{proof}
Let $q=|E(H_p)\setminus E(G)|$. Parity flips on precisely the triples odd in $E$. The triples odd in $H_p$ are rainbow, and at most $hq$ of these become even, since each contains a missing edge. Hence $O_E(V)\le O(V)-O_{H_p}(V)+2hq$. Subtract \eqref{eq:fdf-D-odd} for the balanced cyclic orientation from the same identity for $\Gamma$. Using $e(G)-e(H_p)=e(E)-2q$, $q\le e(E)$ and $t\le h$ gives
\begin{align*}
  2|\FDF(\Gamma)| + D_h(\Gamma) - B_N
  &= t\bigl(e(E)-2q\bigr) - \bigl(O(V)-O_{H_p}(V)\bigr) \\
  &\le (2h-t)e(E) - O_E(V)
   = -2t\,e(E) + \sum_{v\in V}\delta_v^2 - 4T(E),
\end{align*}
by Lemma~\ref{lem:odd-id} and $N=t+2h$. Now $2e(E)=\sum_v\delta_v$ gives \eqref{eq:perturbation}.
\end{proof}

\subsection{Classification and balanced representation of multipartite extremizers}

\begin{theorem}[Multipartite extremizers and sharp losses]\label{thm:multipartite}
Let $N\ge7$ (so $h=\lceil N/3\rceil\ge3$), and let $\Gamma$ be a $\Cfour$-free oriented graph on $N$ vertices with complete multipartite shadow.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Equality $2|\FDF(\Gamma)|=B_N$ holds if and only if the nonadjacency classes form exactly three nonempty parts $A,B,C$ of ordered sizes $a\ge b\ge c\ge1$ whose offset triple $(a-h,b-h,c-h)$ belongs to one of the \emph{eight} zero-loss rows of Table~\ref{tab:multipartite}, and $D_h(\Gamma)=2\,\ind{c=h-2}$.
  \item For each of the ten candidate tripartite shadows $K_{a,b,c}$ in Table~\ref{tab:multipartite}, the exact minimum dispersion $\min D_h(\Gamma)$ and exact triple loss $\mathcal{L}(a,b,c)\coloneqq B_N/2-\max_\Gamma|\FDF(\Gamma)|$ over all $\Cfour$-free orientations $\Gamma$ of $K_{a,b,c}$ are as listed, each attained by the indicated Ferrers-reversal construction \textup{(I--IV)}.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering\small
\caption{Sharp dispersion and triple loss for the ten candidate shadows, with $h=\lceil N/3\rceil\ge3$ and $s=3h-N$. The last column identifies the construction in the proof.}\label{tab:multipartite}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}clccc@{}}
\toprule
$s$ & $(a-h,\,b-h,\,c-h)$ & $\min D_h$ & $\mathcal{L}$ & Construction \\ \midrule
$0$ & $(0,0,0)$   & $0$ & $0$ & I \\
    & $(1,0,-1)$  & $0$ & $0$ & II \\
    & $(1,1,-2)$  & $4$ & $1$ & III \\ \midrule
$1$ & $(0,0,-1)$  & $0$ & $0$ & I \\
    & $(1,-1,-1)$ & $0$ & $0$ & II \\
    & $(1,0,-2)$  & $2$ & $0$ & II \\ \midrule
$2$ & $(0,-1,-1)$ & $0$ & $0$ & I \\
    & $(0,0,-2)$  & $2$ & $0$ & II \\
    & $(1,-1,-2)$ & $2$ & $0$ & II \\
    & $(2,-2,-2)$ & $6$ & $2$ & IV \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{1.\ Necessity of the ten tripartite shadows.}
Assume $2|\FDF(\Gamma)|=B_N$, so $H(\Gamma)=D_h(\Gamma)\ge0$. There are at least two classes (an edgeless graph has $|\FDF|=0<B_N/2$). Let $A,B$ be the two largest classes (sizes $a\ge b\ge1$), and let $C=V\setminus(A\cup B)$ have size $c=N-a-b$. Lemma~\ref{lem:multipartite}(i) immediately forces $c\le b$. Put $r\coloneqq h-c$, $\alpha\coloneqq a-t$, $\beta\coloneqq b-t$, and $P\coloneqq(r-s)\alpha\beta+s(s-1)$; Lemma~\ref{lem:multipartite} \eqref{eq:mp-bound} reads
\begin{equation}\label{eq:mp-R}
  D_h(\Gamma) \le P - \frac{2(a+s)}{3}E_2.
\end{equation}
Since $a\ge b\ge c$, we have $a\ge h\ge r$ (as $c\ge0$). Whenever $r\ge2$, the one-sided Theorem~\ref{thm:ferrers} applied to $(A,B)$ (with $e=0$, requiring only $|A|\ge r$) gives $D_h(\Gamma)\ge Q_0(r)$. For $r\ge3$, using $4\alpha\beta\le(r+s)^2$ gives
\[
  12\bigl(Q_0(r)-P\bigr) \ge r\bigl(5r^2-3(4+s)r+4+3s^2\bigr) + 3s(s-2)^2 > 0,
\]
since the quadratic in parentheses is positive at $r=3$ and increasing for $r\ge3$ for every $s\in\{0,1,2\}$. Hence $r\in\{0,1,2\}$, and $c=h-r\ge1$ since $h\ge3$.

We have $s-r\le\beta\le\lfloor(r+s)/2\rfloor$ and $\alpha=r+s-\beta$. Extend $Q_0$ by $Q_0(0)=Q_0(1)=0$. If $r=s$ then $P=s(s-1)=Q_0(r)$ throughout the interval. If $r<s$, the only possibility is $(r,s,\beta)=(1,2,1)$ and $P=0$. For $r>s$ the pairs $(r,s)$ are $(1,0),(2,0),(2,1)$. In each, $P$ increases to $Q_0(r)$ at the right endpoint. Thus $Q_0(r)\le D_h\le P\le Q_0(r)$. $D_h=P$ in \eqref{eq:mp-R} forces $E_2=0$, so $C$ is one nonempty class. The maximizing values of $\beta$ give exactly Table~\ref{tab:multipartite}. On these shadows \eqref{eq:fdf-H-D} and \eqref{eq:mp-split} give
\begin{equation}\label{eq:row-gap}
  2|\FDF(\Gamma)| + D_h(\Gamma) = B_N + 2\,\ind{c=h-2}.
\end{equation}
Thus it suffices to minimize $D_h$ on each row.

\emph{2.\ Lower bounds on $D_h$.}
For $c=h-2$ a sink of $A\cup B$ (Lemma~\ref{lem:bip-sink}) has out-degree at most $h-2$, contributing at least two. On $(1,1,-2)$ a source of $A\cup B$ has out-degree at least $h+1$, contributing at least two more. Thus $D_h\ge4$ on this row.

For $(2,-2,-2)$ write $(a,b,c)=(k+4,k,k)$ with $k=h-2\ge1$. Suppose $\sum_v\pos{k+1-o_v}\le2$. Take sinks $p,q$ of $A\cup B,A\cup C$ respectively. Both have out-degree at most $k$. If they coincide, their common out-degree is zero. Otherwise each has out-degree $k$, so $p\to C$ and $q\to B$, ruling out $p\in B,q\in C$ simultaneously. In either case every other vertex has out-degree at least $k+1$, and after exchanging $B,C$ we may take $p\in A$.

Put $A'=A\setminus\{p,q\}\ne\emptyset$. A sink $u$ of $A'\cup B$ must lie in $B$, since a vertex of $A'$ with no arcs into $B$ has out-degree at most $k$. Its only possible out-neighbors are in $C\cup\{p\}$, since if $q\in A$ differs from $p$ then $q\to B$. Hence $u\to C$, ruling out $q\in C$. Now $p,q\in A$ and symmetrically a sink of $A'\cup C$ lies in $C$ and beats all of $B$, a contradiction. Thus the sum is at least three and $D_h\ge6$ since $(k+2-o)(k+1-o)\ge2\pos{k+1-o}$ for integer $o$.

\emph{3.\ Sharp Ferrers-reversal constructions \textup{(I--IV)}.}
Label the parts $A_1,\dots,A_a$, $B_1,\dots,B_b$, and $C_1,\dots,C_c$. Starting from $A\to B\to C\to A$, pick weakly decreasing lists $\rho=(\rho_1,\dots,\rho_a)$ in $[0,b]$, $\sigma=(\sigma_1,\dots,\sigma_b)$ in $[0,c]$, and $\tau=(\tau_1,\dots,\tau_c)$ in $[0,a]$. Reverse $A_i\to B_j$ for $j\le\rho_i$, $B_j\to C_\ell$ for $\ell\le\sigma_j$, and $C_\ell\to A_i$ for $i\le\tau_\ell$. Each cross pair is nested, so the orientation is $\Cfour$-free by Proposition~\ref{prop:nesting}, with out-degrees
\[
  o(A_i)=b-\rho_i+\tau'_i,\qquad
  o(B_j)=c-\sigma_j+\rho'_j,\qquad
  o(C_\ell)=a-\tau_\ell+\sigma'_\ell,
\]
where $\rho'_j=\#\{i:\rho_i\ge j\}$ and similarly for $\sigma',\tau'$. Write $v^{[m]}$ for $m$ copies of $v$. In the four cases below, all degrees are out-degrees.
\begin{enumerate}[label=\textup{\Roman*.},leftmargin=2.1em]
  \item All three lists vanish. The degrees $a,b,c$ belong to $\{h-1,h\}$.
  \item Take $\rho=(b-1,0^{[a-1]})$, $\sigma=0^{[b]}$, $\tau=1^{[c]}$. The degrees on $A$ are $c+1,b,\ldots,b$, on $B$ they are $c+1,\ldots,c+1,c$, and on $C$ they are $a-1$. Only $B_b$ can contribute to $D_h$, giving $2\,\ind{c=h-2}$.
  \item For $(1,1,-2)$ take $\rho=(h,h-1,1^{[h-2]},0)$, $\sigma=(h-2,0^{[h]})$, $\tau=2^{[h-2]}$. Only $A_a,B_b$ have degrees outside $\{h-1,h\}$, namely $h+1,h-2$. Thus $D_h=4$.
  \item For $(2,-2,-2)$ take $\rho=(k-1,k-1,0^{[k+2]})$, $\sigma=(1^{[k-1]},0)$, $\tau=(k+2,2^{[k-1]})$. The last two vertices of $A$ and the last of $B$ have degree $k=h-2$. All others have degree $k+1$ or $k+2$, also when $k=1$. Thus $D_h=6$.
\end{enumerate}
Combining Parts~1--3 with \eqref{eq:row-gap} establishes both assertions of the theorem.
\end{proof}

\begin{theorem}[Balanced representation]\label{thm:balanced-rep}
Let $N\ge7$, and let $\Gamma$ be a $\Cfour$-free oriented graph on $V$ with complete multipartite shadow satisfying $2|\FDF(\Gamma)|=B_N$. Then there exists a $\Cfour$-free orientation $\Gamma'$ of a balanced complete tripartite graph on the same labelled vertex set $V$ with $\FDF(\Gamma')=\FDF(\Gamma)$, obtained from $\Gamma$ by at most two single-vertex transfer moves. Two moves are necessary in general: there is a $\Cfour$-free extremizer on $K_{4,2,1}$ at $N=7$ that cannot be balanced by any single transfer move.
\end{theorem}

\begin{proof}
Take the parts $A,B,C$ of Theorem~\ref{thm:multipartite}, with $a\ge b\ge c$. We may assume $a-c>1$.

\emph{Single-vertex transfer.}
For a permutation $(X,Y,Z)$ of the parts, a vertex $x\in X$ is \emph{transfer-eligible} from $X$ to $Y$ if $Z\to x\to Y$. Put $X'=X\setminus\{x\}$ and move $x$ to $Y$ by replacing $x\to Y$ with $x\to X'$, leaving all other arcs unchanged. Any induced $\Cfour$ through $x$ would require both an incoming and an outgoing arc between $x$ and a single other part. Hence the new orientation remains $\Cfour$-free.

The in-neighbors of $x$ remain exactly $Z$. By \eqref{eq:fdf-def}, the link of $x$ in $\FDF$ is the same before and after the move, namely
\[
  \binom Z2 \;\cup\; \bigl\{\{u,v\}:u\in X',\,v\in Y\bigr\}
  \;\cup\; \bigl\{\{z,w\}:z\in Z,\,w\in X'\cup Y,\,w\to z\bigr\}.
\]
Indeed, a pair in $Z$ gives an in-star. A pair in $X'$ or in $Y$ leaves $x$ isolated or with out-degree two, while a pair between them always qualifies. With just one $z\in Z$, the arc $z\to x$ forces $w\to z$ and this suffices. Triples avoiding $x$ are unchanged, proving labelled equality.

\emph{Balancing in at most two moves.}
Suppose $(a-h,b-h,c-h)$ is one of the five unbalanced zero-loss rows, so $c\in\{h-2,h-1\}$ and either $a=b=h$ or $a=h+1$ with $b\in\{h-1,h\}$. Pick a sink $x$ of $A\cup B$; then $o_x\le c$, and $D_h=2\,\ind{c=h-2}$ forces $o_x=c$ (so $x$ beats all of $C$ and loses to the opposite part of $A\cup B$) and $o_v\in\{h-1,h\}$ for every $v\neq x$. If $x\in A$, or if $a=b$ (swapping $A,B$), moving $x$ from $A$ to $C$ produces balanced sizes $(a-1,b,c+1)$ in one move.

Otherwise $x\in B$ and $a=h+1$. We find $y\in A$ with $C\to y\to B$. If $b=h$, a source of $A\cup B$ lies in $A$ since every out-degree is at most $h<a$, and its arcs to $B$ exhaust this bound. If $b=h-1$, take a sink of $A\cup C$. A sink in $C$ would lose to $x$ and have out-degree at most $b-1=h-2$, impossible away from $x$. Thus the sink lies in $A$ and must beat all of $B$ to reach out-degree $h-1$.
Transferring $y$ from $A$ to $B$ yields sizes $(h,b+1,c)$, which are already balanced if $b=c=h-1$. Otherwise $x\in B$ still loses to all of $A\setminus\{y\}$ and beats all of $C$, so transferring $x$ from $B\cup\{y\}$ to $C$ yields balanced sizes $(h,b,c+1)$ in two moves.

\emph{Sharpness at $N=7$.}
On $K_{4,2,1}$ ($h=3$), using the Ferrers-reversal notation from Part~3 of the proof of Theorem~\ref{thm:multipartite}, take $\rho=(1,1,1,0)$, $\sigma=(1,0)$, $\tau=(3)$. Its out-degrees are $(2,2,2,2)$ on $A$, $(3,1)$ on $B$, and $(2)$ on $C$, giving $D_3=2$ and $2|\FDF|=46=B_7$. The only single transfer move reaching balanced sizes $(3,2,2)$ moves some $x\in A$ to $C$, requiring $B\to x$; yet $\rho_i\le1<2$ for every $i$, so every vertex of $A$ beats $B_2\in B$ and no single balancing transfer exists.
\end{proof}

\begin{remark}[Balanced $K_{n,n,n}$ extremizers and Kostochka's family]\label{rem:kostochka}
For $N=3n\ge9$, Theorem~\ref{thm:balanced-rep} reduces the complete multipartite case to $K_{n,n,n}$ without changing any labelled triple. Proposition~\ref{prop:nesting} and $\sum_v o_v=3n^2$ give Ferrers nesting and $o_v=n$ everywhere. In the cyclic incidence matrices $M_{AB},M_{BC},M_{CA}$, each row-sum partition is therefore the preceding column-sum partition, conjugate to the preceding row-sum partition. Three conjugations return to the first partition, so all three coincide with a self-conjugate $\lambda$. Sorting each part by decreasing out-degree into the next makes every matrix $\ind{j\le\lambda_i}$. The diagonal hook lengths of such a diagram form an arbitrary subset of $\{1,3,\dots,2n-1\}$. This gives $2^n$ diagrams, possibly fewer hypergraph isomorphism classes, and recovers the Kostochka family \cite{Kostochka1982,FonDerFlaass1988}.
\end{remark}

\section{Formal Verification and Related Work}\label{sec:formal}

\subsection{Formalization and reproducibility}
The \href{https://github.com/u5n/fon-der-flaass-conjecture}{Lean repository} pins Lean~4.36.0 and Mathlib. The all-order proof treats the three residue classes together and reuses the Ferrers and clone lemmas from the divisible-order proof. Proposition~\ref{prop:finite} uses \texttt{decide +kernel}. Table~\ref{tab:lean-map} gives the main declarations. See \texttt{docs/modules.md} for the module guide and \texttt{Results.lean} for theorem types. Some intermediate statements use different normalizations. For example, Proposition~\ref{prop:exterior}(a) follows for real $v$ by applying the integer version to $\lceil v\rceil$. The one-sided form of Theorem~\ref{thm:ferrers} appears as the private lemma \texttt{qsum\_one\_side} in \texttt{MultipartiteClassification.lean}.

\begin{table}[ht]
\centering\footnotesize
\caption{Principal results and their public Lean~4 declarations (namespace \texttt{FonDerFlaassV2} unless noted).}\label{tab:lean-map}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Paper result & Public Lean declaration(s) \\ \midrule
Theorem~\ref{thm:exact} (all $N$, attainment) & \texttt{fdf\_exact\_all\_N}, \texttt{fdf\_exact\_sharp\_all\_N}, \\
 & \texttt{turan34\_exact\_all\_N}, \texttt{turan34\_exact\_sharp\_all\_N} \\
Corollary~\ref{cor:any-N} (density) & \texttt{turan34\_asymptotic\_all\_N} \\
Global reduction \& unified proof & \texttt{shiftedH3\_exact}, \texttt{unified\_core\_bound} \\
Core selection, repair \& exterior & \texttt{ScoreBest.caps}, \texttt{shiftedRepair\_eq}, \\
 & \texttt{shiftedExterior\_ordinary}, \texttt{shiftedExterior\_strict} \\
Prop.~\ref{prop:crossing} \& Cor.~\ref{cor:nocore} & \texttt{shifted\_noCore\_reduction}, \texttt{shifted\_noCore\_bound} \\
Thms.~\ref{thm:ferrers}, \ref{thm:clone} \& Lem.~\ref{lem:one-nbhd} & \texttt{Fdf.qsum\_ferrers}, \texttt{Fdf.qsum\_clone\_bounds}, \\
 & \texttt{shifted\_neighborhood} \\
Propositions~\ref{prop:large} \& \ref{prop:finite} & \texttt{shiftedBest\_large}, \texttt{shiftedBest\_finite}, \texttt{ShiftedFinite.checked} \\
Propositions~\ref{prop:nonunique}--\ref{prop:rigidity} & \texttt{fdf\_triple\_nonuniqueness\_all\_N}, \texttt{fdf\_dense\_equality\_structure}, \\
 & \texttt{clean\_iff\_nested}, \texttt{local\_rigidity} \\
Theorem~\ref{thm:multipartite} (classification) & \texttt{multipartite\_equality\_realizable\_iff}, \\
 & \texttt{excluded\_row\_11m2\_sharp}, \texttt{excluded\_row\_2m2m2\_sharp} \\
Theorem~\ref{thm:balanced-rep} \& Remark~\ref{rem:kostochka} & \texttt{balanced\_representation\_of\_multipartite\_extremizer}, \\
 & \texttt{two\_moves\_needed\_at\_7}, \texttt{balanced\_mul3\_self\_conjugate\_ferrers}, \\
 & \texttt{card\_selfConjFerrers} \\
\bottomrule
\end{tabular}
\end{table}

The audit restates the all-order and divisible-order bounds directly in terms of the arc relation and three-element subsets. With the pinned dependencies installed, run
\begin{verbatim}
lake build
lake env lean --trust=0 Audit.lean
\end{verbatim}
The audit prints $29$ axiom reports. The verification workflow imports \texttt{Corollaries} for three more. Each of these $32$ results uses exactly \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. For the finite certificate \texttt{ShiftedFinite.checked} only \texttt{propext} and \texttt{Quot.sound} occur. Three checkers accepted the exported proofs in separate runs (\texttt{leanchecker}, \texttt{leanchecker-paranoid} and \mbox{\texttt{con-ron {-}{-}verified}}).

\subsection{Comparison with Bettens}
Bettens \cite{Bettens2026} proved Razborov's asymptotic conjecture \cite[Conjecture~2]{Razborov2011}. His \texttt{FdF.Bridge.fdf\_conjecture} bounds the density of $G(\Gamma)=\FDF(\Gamma)$ by $5/9+\varepsilon$ for each rational $\varepsilon>0$ at all sufficiently large orders.

For shadow density $a\ge2/3$ Bettens uses Goodman's bound, and for $a\le6626/10000$ an order-six flag-algebra semidefinite certificate on $19{,}305$ types. Near $2/3$ he uses Razborov's stability framework, two order-four coloured certificates and a $207$-piece rational inequality \cite[pp.~2--9, 25--26]{Bettens2026}.

For a finite consequence, replace each vertex by $k$ independent twins. The blow-up $\Gamma[k]$ stays $\Cfour$-free by Section~\ref{sec:clone}. A triple in $\FDF(\Gamma[k])$ projects to a triple of $\FDF(\Gamma)$ or to an arc with its tail repeated. Thus
\[
  |\FDF(\Gamma[k])| = k^3|\FDF(\Gamma)| + M k\binom{k}{2}.
\]
Letting $k\to\infty$ gives $2|\FDF(\Gamma)|+M\le5N^3/27$ (see also the weighted functional in \cite{Phan2025}). At $N=3n$ this gives $2|\FDF|\le B_N+3n^2-M$, sufficient for $M\ge3n^2-1$ by parity. At general orders the difference from $B_N$ is $N^2/3-M+O(N)$. Proposition~\ref{prop:dense} gives the exact bound and necessary conditions for equality for $M\ge\lfloor N^2/3\rfloor$ without a cycle restriction. Theorem~\ref{thm:exact} covers every admissible orientation. The repository's \href{https://github.com/u5n/fon-der-flaass-conjecture/blob/main/docs/bettens-comparison.md}{comparison note} analyzes the certificate margins.

Both formalizations use exact arithmetic. Bettens reports $22$ additional evaluation axioms from compiled checks in Lean~4.33.0 \cite[pp.~25--26]{Bettens2026}. Here the Lean kernel reduces the finite comparisons directly.

\section*{Acknowledgments}
The author thanks \texttt{goldbach.tech} for the divisible-order target and its independent kernel verification, and \texttt{Vilin97} for the \href{https://github.com/LeanPool/lean-pool/pull/1456}{Lean Pool port}, whose interval traversal and lookup proof we adapted. The author used Codex (\texttt{gpt-6.3-astra}) and Gemini (\texttt{gemini 4 neon}, via Antigravity) for exploration, formalization, auditing and manuscript preparation, and takes responsibility for the mathematics and verification. The Zenodo concept DOI is \href{https://doi.org/10.5281/zenodo.25297850}{\texttt{10.5281/zenodo.25297850}}.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}